\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage[textwidth=144mm,textheight=224mm,centering,headheight=16pt,headsep=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,array,booktabs}
\usepackage{xcolor,fancyhdr,microtype,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{21,46,61}
\definecolor{sea}{RGB}{4,99,102}
\definecolor{warm}{RGB}{156,65,22}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,pdfencoding=auto,psdextra]{hyperref}
\hypersetup{pdftitle={Optimal bit length for permutation group orders},
pdfsubject={Subgroup orders and automorphisms of graphs},
pdfkeywords={permutation groups, graph automorphisms, prime partitions, factorials}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{mainthm}{Theorem}

\newtheorem{lem}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\A}{\mathcal A}
\newcommand{\M}{\mathcal M}

\newcommand{\calP}{\mathcal P}
\newcommand{\calF}{\mathcal F}

\newcommand{\Out}{\operatorname{Out}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\PSL}{\operatorname{PSL}}
\newcommand{\PSU}{\operatorname{PSU}}
\newcommand{\PSp}{\operatorname{PSp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Pa}{\operatorname{P}\!\Omega}

\newcommand{\ex}{\mathbb E}
\newcommand{\pr}{\mathbb P}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\seqid}[1]{\href{https://oeis.org/#1}{#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Optimal bit length for\\[3pt] permutation group orders\par}
\medskip
{\large Sponsored by David Ganz\par}
\smallskip
{\small December 2026}
\end{center}
\begin{abstract}
How many bits specify the order of a permutation group of degree
$n$ when the decoder knows $n$? The optimal worst-case length is
$\Theta(\sqrt{n/\log n})$. A polynomial-time encoder needs only
the integer and the degree. The lower bound holds even for automorphism
groups of trees of diameter four. The upper bound closes the logarithmic
gap in the oblivious enumeration problem of Beals, Chang, Gasarch and
Tor\'an.

Write $Z=\sqrt{n/\log n}$, with natural logarithms. The logarithms
of the numbers of distinct orders for subgroups of $S_n$ and for
automorphism groups of connected planar graphs of diameter two differ
by $o(Z)$. The corresponding logarithm for solvable subgroups is
$(2\pi/\sqrt{3}+o(1))Z$. For trees we identify the logarithm, up to
$o(Z)$, with that of the Jordan--P\'olya counting function evaluated
at $(n\log n)^{n/2}$. Both the lower and the upper limits after division
by $Z$ strictly increase from trees to connected planar graphs of
diameter two.

The code uses bounded variation of consecutive prime valuations on
dyadic intervals. For the sharper comparisons we isolate a set of
composition factors whose total cost is at most $n-1$. In the prime
range carrying the leading term, the surviving data are products of
primes and factorials with a common additive budget.
\end{abstract}



\medskip
\noindent\textbf{Scope.} The encoder assumes access to the order
or to generators. The graph bounds count possible answers at fixed
size. The comparison with trees preserves both limiting constants
separately, without assuming their equality.

\clearpage
\tableofcontents

\section{What is being counted}\label{sec:main}

Let $S_n$ act on $n$ letters. If someone gives us an integer
$m$ and assures us that $m=|G|$ for some $G\le S_n$, we can
always write down $m$ in binary. For $G=S_n$ this takes about
$n\log_2 n$ bits. Telling the recipient to form $n!$ takes very
few bits. We ask how far this saving extends to the least
compressible order, with an effective decoding rule.

For a collection of finite groups we count each integer order just
once. For a collection of graphs on $n$ vertices we count the
distinct orders of their full automorphism groups. Graphs throughout
are finite, undirected, simple and uncolored. Write
\[
 \A_n=\{|G|:G\le S_n\}, \qquad A(n)=|\A_n|.
\]
Introduce the following counts in addition to $A(n)$.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Count & Objects giving the orders\\
\midrule
$A^+(n)$ & subgroups of $\Alt(n)$\\
$S(n)$ & solvable subgroups of $S_n$\\
$B(n)$ & all graphs on $n$ vertices\\
$P(n)$ & connected planar graphs of diameter two\\
$T(n)$ & trees on $n$ vertices\\
$T_4(n)$ & trees of diameter four\\
\bottomrule
\end{tabular}
\end{center}
In each graph row the vertex count is $n$. A diameter constraint
means equality. We use $\log$ for the natural logarithm, and for
$n\ge 3$ put
\begin{equation}\label{scales}
 Y=Y_n=\sqrt{n\log n},\qquad Z=Z_n=\sqrt{n/\log n}.
\end{equation}
Thus $YZ=n$, $Y/Z=\log n$, and there are asymptotically $2Z$ primes
through $Y$. The two quantities determine, respectively, the prime
sizes and the number of coordinates that matter most.

\subsection{Coding and oblivious enumeration}

An encoder takes the degree $n$ and an integer from $\A_n$. It
returns a binary word. The decoder takes $n$ and a word. It must
recover the integer on the image of the encoder. We measure running
time in the degree, as for explicitly given permutations. Equivalently
one may give $n$ in unary. The code is canonical in the sense that
equal orders at the same degree receive identical words regardless
of the groups realizing them.

\begin{mainthm}[Order descriptions]\label{thm:code}
There are deterministic polynomial-time encoding and decoding
algorithms with a common word length $L(n)=O(Z)$ computable from
$n$. In particular an encoder can start with generators of a
permutation group, using polynomial time in the degree and input
length. Conversely any encoder and decoder, even allowing words
of varying lengths and unlimited running time, require maximum
length $\Omega(Z)$ for the orders from trees of diameter four.
Consequently
\[
  \log T_4(n)\asymp \log B(n)\asymp\log A(n)\asymp Z.
\]
\end{mainthm}

The decoder gives an oblivious list. On the single input $n$,
running through the words gives a list with $2^{O(Z)}$ entries,
polynomial work per index and every order present. Duplicates and
extraneous entries are permitted. The encoder has no obligation to
recognize the set $\A_n$ on unpromised inputs.

Beals, Chang, Gasarch and Tor\'an \cite[Theorem 6.3 and
\S7]{bcgt} gave an oblivious list with logarithm $O(Y)$ and
a lower bound of order $Z$. Their lower bound uses subsets of
primes and disjoint cycles. Theorem~\ref{thm:code} removes the
factor of $\log n$ between the two exponents. A list depending on
the graph itself is a different model. In particular, the theorem
does not give an algorithm for finding the automorphisms of an
unrestricted input graph. It also gives no lower bound on the
number of adaptive queries needed by an algorithm that can inspect
the graph.

\subsection{A reduction to integers with two kinds of factors}

Let $\M_n$ be the set of integers
\begin{equation}\label{mixed}
   \prod_{i=1}^r p_i \prod_{j=1}^s d_j!,
   \qquad
   \sum_i p_i+\sum_j d_j\le n ,
\end{equation}
where the $p_i$ are primes and the $d_j$ are integers at least two.
Both lists allow repetitions and may be empty. Denote by
$\calF_n$ the corresponding set with only factorials, and by
$\calP_n$ the set with only primes. Use $M(n),F(n),Q(n)$ for
the three cardinalities. We count the \emph{values} in
\eqref{mixed}. Two decompositions of the same integer give one
entry. In particular, multiplying the generating series for two
kinds of partitions without addressing collisions would generally
overcount.

Each value in $\M_n$ is a subgroup order. Take disjoint cyclic
groups on prime numbers of letters and symmetric groups on the
remaining specified blocks. The unused letters are fixed. We will
show that this supply of orders suffices up to an error smaller
than the main scale in the logarithm.

\begin{mainthm}[Comparison at fixed degree]\label{thm:comparison}
For each $U$ in $\{A^+,B,P,M\}$,
\begin{equation}\label{maincomparison}
        \log A(n)-\log U(n)=o(Z).
\end{equation}
For trees,
\begin{equation}\label{treecomparison}
 \log T(n)=\log T_4(n)+o(Z)=\log F(n)+o(Z).
\end{equation}
\end{mainthm}

For $A^+$, intersecting a subgroup with $\Alt(n)$ already loses
at most a factor of two in the number of possible orders. The
main issue is $P$. For example the order of the simple group
$\PSL_2(p)$ involves the prime $p$ and both neighbors $p-1,p+1$.
Realizing one factor at a time by an arbitrary graph construction
may exceed the degree by a fixed factor. Such a loss would spoil
\eqref{maincomparison}. We account for the neighboring integers
over the entire family of primes at once.

\subsection{Leading constants and a strict gap}

The classical Jordan--P\'olya counting function is
\[
 J(x)=\#\{m\le x:m \text{ is a product of factorials}\}.
\]
In this definition one bounds the value of the product. In $F(n)$
one bounds the sum of its arguments. Define
\[
 X_n=Y_n^n=(n\log n)^{n/2},\qquad c=\frac{2\pi}{\sqrt 3}.
\]

\begin{mainthm}[Prime and factorial scales]\label{thm:constants}
One has
\begin{align}
   \log S(n)&=\log Q(n)+o(Z)=(c+o(1))Z,\label{solvc}\\
   \log T(n)&=\log J(X_n)+o(Z).\label{Jformula}
\end{align}
The asymptotic in \eqref{solvc} also holds for abelian subgroups
and for the orders of solvable full automorphism groups of connected
planar graphs on $n$ vertices.
\end{mainthm}

We prove \eqref{Jformula} by converting between the two budgets.
Most of the information comes from factorials with arguments of
order $Y$ on a logarithmic scale. Their logarithmic value per unit
of argument is close to $\log Y$. A separate argument controls
the many smaller factorials that a value budget can buy.

For a count $U$ let
\[
 \underline h(U)=\liminf_{n\to\infty}\frac{\log U(n)}{Z_n},
 \qquad
 \overline h(U)=\limsup_{n\to\infty}\frac{\log U(n)}{Z_n}.
\]
All counts in the following statement are positive for large $n$.
\begin{mainthm}[Extra choices from cycles]\label{thm:strict}
For $h=\underline h$ and for $h=\overline h$,
\begin{equation}\label{chain}
 0<c=h(S)\le h(T)=h(T_4)<h(P)=h(B)=h(A)<\infty .
\end{equation}
In particular $\liminf \log A(n)/Z_n>2\pi/\sqrt3$.
\end{mainthm}

The strict inequality compares like limits. We do not assume the
existence of a leading constant for $A(n)$ or $T(n)$. The proof
uses a property visible in a factorial product itself. Its prime
valuations never increase as the prime increases. At sufficiently
large primes many adjacent pairs have equal valuations. A cycle
can raise the second valuation of such a pair. The resulting
increase tells the reader exactly which choices were made.

\subsection{Context}

The subgroup count and the order count differ dramatically.
Roney-Dougal and Tracey \cite{rt} obtain $2^{n^2/16+o(n^2)}$ for
the number of subgroups of $S_n$. Even the class of subgroups of
a fixed prime-power order can be large. Naughton and Pfeiffer
\cite{np} study statistics of the subgroup pattern. Tabulations
of the order counts for symmetric and alternating groups, graphs
and trees appear as \seqid{A218913}, \seqid{A218914}, \seqid{A095348} and
\seqid{A391694} in \cite{oeis}. The order of an element concerns a
cyclic subgroup only. Even the large element orders studied in
Landau's problem \cite{landau} allow at most one prime power per
prime in their least common multiple.

The arithmetic question in \eqref{Jformula} is close to recent
work on products of factorials. De Koninck, Doyon,
Razafindrasoanaivolala and Verreault \cite{ddrv} use products of
prime factorials for a lower bound. Sanna \cite[Theorem 1.1]{sanna}
establishes the order of growth of $\log J(x)$, with explicit
upper and lower constants. We use the same uniqueness of products
of prime factorials. We give separate arguments for the order of
growth needed here. In Section~\ref{sec:JP} we give the precise
correspondence between the limiting constants for the two
problems. We also explain what Sanna's numerical upper bound
implies for the order counts.

A structural description of planar graph automorphism groups
is given by Klav\'ik, Nedela and Zeman \cite{knz}. Our lower
bound needs only graphs obtained by adjoining a universal vertex
to a union of stars, cycles and isolated vertices. Keeping track
of the number of vertices, even those used to make components
distinguishable, is essential. The use of trees invokes the
classical recursive description of tree symmetries by branches
\cite{jordan,knz}.
We include the numerical argument.

For the complexity of computing an order, the algorithm of Furst,
Hopcroft and Luks \cite{fhl} starts with an explicit generating
set. The question of evaluating predicates on graph automorphism
orders has its own reductions, for instance those in
\cite{ganz}. Here we ask for the size of a message containing the
whole answer once it is known. The prime factorization involved in
this encoding uses trial division through $n$, since $m$ divides
$n!$.

\subsection{Organization and dependencies}

The proof has two stages. For the code we give a linear bound on
a weighted sum over composition factors. We transfer this bound
to variation of valuations. A counting argument for integer
vectors gives both the code and a uniform estimate for primes
outside any fixed interval $[aY,bY]$. A tree construction supplies
the matching lower bound. This part establishes
Theorem~\ref{thm:code} independently of the precise comparisons.

For the second stage we refine the weight. On a carefully chosen
set of simple groups the sum has leading coefficient one. A
fixed-modulus prime number theorem shows that the exclusions
do not cost a main term. We then compare the remaining valuation
vectors to the ones from \eqref{mixed}. The proofs for trees,
solvable groups and the strict inequality proceed from this
comparison and from intermediate estimates also valid on their own.

The classification of finite simple groups enters the upper
estimate for general permutation groups. We spell out the
consequences of the order and index tables that are needed. The
tree estimates use no classification. For solvable groups the
proof uses just the elementary abelian case of the permutation
group arguments. Throughout, effective coding and asymptotic
estimates on the number of possibilities are separate conclusions.

\section{Two measures on integers}\label{sec:measure}

For a prime $p$ and a positive integer $m$ write $v_p(m)$ for the
exponent of $p$ in $m$. Our first measure is completely additive,
\begin{equation}\label{sigmadef}
 \sigma(m)=\sum_{p}p\,v_p(m).
\end{equation}
For an interval $I$ with primes $p_1<\dots<p_u$, put $e_i=v_{p_i}(m)$,
append $e_{u+1}=0$, and set
\begin{equation}\label{vardef}
 V_I(m)=\sum_{i=1}^{u}|e_i-e_{i+1}|.
\end{equation}
An empty sum is zero. The final step to zero matters. Without it
one could change every valuation on the interval by the same amount
at zero cost. The second measure is subadditive under multiplication
by the triangle inequality, including the final step.

\begin{lem}\label{lem:sigma}
For $a\ge 2$, $\sigma(a)\le a$. If $I\subseteq[y,\infty)$, $y>1$,
then
\[
  V_I(a)\le 2\sum_{p\in I}v_p(a)
       \le \frac{2}{y}\sigma(a).
\]
The variation estimate also holds for $a=1$.
\end{lem}

\begin{proof}
If $b,c\ge 2$ are integers, $bc\ge b+c$. Induction on the number
of prime factors counted with multiplicity bounds their sum by
their product. For the second assertion, a term $e_i$ occurs
in at most two differences, and every term in the restricted
prime sum has weight at least $y$ in \eqref{sigmadef}.
\end{proof}

The sum \eqref{sigmadef} accurately measures the number of letters
used by disjoint cycles that are allowed to rotate independently.
Its behavior changes when all letters of a block may be permuted.
For instance
\[
 \sigma(d!)\ge\sum_{d/2<p\le d}p\gg d^2/\log d
\]
by the prime number theorem. Nevertheless a whole product of such
orders is inexpensive in the second measure.

\begin{lem}[Factorial variation]\label{lem:factvar}
Suppose $m=\prod_j d_j!$, $d_j\ge 1$, with $\sum_j d_j\le N$.
For $I\subseteq [y,\infty)$, $y\ge 2$,
\[
          V_I(m)\le\frac{N}{y-1}.
\]
\end{lem}

\begin{proof}
Count the contributions to $v_p(d!)$ from multiples of $p,p^2,\ldots$,
counting each multiple once for each power dividing it. Thus
\begin{equation}\label{legendre}
 v_p(d!)=\sum_{h\ge1}\lfloor d/p^h\rfloor\le d/(p-1).
\end{equation}
Each summand is nonincreasing with the prime. The same is true
after summing over $j$. All differences in \eqref{vardef} have one
sign, so the sum is the initial valuation when the list is nonempty.
\end{proof}

\begin{example}
Consider $m=19!\,13!\cdot17^2$.
On the primes $11,13,17,19$ the factorial part has valuations
$(2,2,1,1)$. Their differences ending in zero are $(0,1,0,1)$.
The additional prime square gives the differences $(0,-2,2,0)$.
The actual list of differences is $(0,-1,2,1)$. In the code below
we store this last list directly, without specifying which cycles
or which factorials were used.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.42cm,y=.72cm,font=\small]
\foreach \j in {1,2,3} {
 \draw[gray!28] (0,\j)--(5.4,\j);
 \node[left] at (0,\j) {$\j$};
}
\draw[-{Stealth}] (0,0)--(5.6,0);
\draw[-{Stealth}] (0,0)--(0,3.85) node[left] {$e_i$};
\foreach \x/\p in {1/11,2/13,3/17,4/19} {
 \node[below] at (\x,0) {$\p$};
}
\node[below] at (5,0) {end};
\draw[sea,line width=1.6pt] (1,2)--(2,2)--(3,1)--(4,1)--(5,0);
\draw[warm,line width=1.2pt,dashed] (1,2)--(2,2)--(3,3)--(4,1)--(5,0);
\foreach \x/\h in {1/2,2/2,3/1,4/1,5/0} {
 \fill[sea] (\x,\h) circle (2.3pt);
}
\fill[warm] (3,3) circle (2.3pt);
\draw[<->,warm] (3,1.12)--(3,2.85) node[midway,right] {$+2$};
\end{tikzpicture}
\caption{The solid line gives the factorial contribution. At $17$
the change of two units affects two differences. Cancellation in the
first of them saves variation.}
\label{fig:variation}
\end{figure}

For group orders we will prove the following uniform assertion.
For an absolute constant $C$ and any interval above $y\ge2$,
\begin{equation}\label{wanted}
              V_I(|G|)\le Cn/y \qquad(G\le S_n).
\end{equation}
In contrast, divisibility by $n!$ alone only controls individual
entries by $n/(p-1)$. To see the difference, take every second
prime in $[y,2y)$ and include its full contribution to $n!$,
dropping the intervening primes. For $2y\le n/2$, this divisor can
have variation of order $n/\log y$, by the prime number theorem.
On growing intervals the saving in \eqref{wanted} is therefore
substantial.

\section{Simple groups and additive costs}\label{sec:simple}

For a nontrivial finite simple group $D$ put
\[
 \mu(D)=\min\{[D:U]:U<D\}.
\]
The action on cosets of a proper subgroup is faithful, since
its kernel is a proper normal subgroup. A nontrivial orbit of any
faithful action gives such a coset action. Thus $\mu(D)$ is the
least degree of a faithful permutation action. In particular
$\mu(C_p)=p$. For $D=\Alt(d)$, $d\ge5$, one has $\mu(D)=d$,
since $d!/2>(d-1)!$. Every nonabelian simple group has
$\mu(D)\ge5$ by solvability of $S_4$.

We need a bound for the part of a simple group order that is not
covered by the factorial argument. We also need a count of the
isomorphism types that may contribute on the principal scale.
We give the details separately because these uses of classification
have different quantitative requirements.

\begin{prop}[Simple group estimates]\label{prop:simple}
Absolute constants suffice in the following assertions.
\begin{enumerate}
\item For a nonabelian simple group $D$ one has
$|\Out D|\ll \mu(D)$.
\item If $D$ is nonabelian simple and is not isomorphic to an
alternating group, then
\begin{equation}\label{sigmasimple}
                    \sigma(|D|)\ll\mu(D).
\end{equation}
\item The number of nonabelian simple isomorphism types $D$ with
$\mu(D)\le x$ which are neither alternating nor isomorphic to
$\PSL_2(p)$ for a prime $p$ is
$O(\sqrt x\log(2x))$ for $x\ge2$.
\end{enumerate}
\end{prop}

\subsection{The classification inputs}

We use the classification of finite simple groups in its ordinary
list form \cite{gls,wilson}. We use the minimum-index estimates
collected by Guest, Morris, Praeger and Spiga
\cite[\S3, Table 4]{gmps}. For the orders and outer automorphism
groups we use the introductory tables of the \emph{Atlas}
\cite[Table 5]{atlas} and the classical group formulas
\cite{kl,wilson}. We give the weaker bounds we extract to make
clear the treatment of varying dimensions, small fixed fields and
twisted families.

Throughout the tables $q=\ell^f$ is a prime power. The notation
$\PSU_d(q)$ uses the defining Hermitian space over $\F_{q^2}$.
The field parameters for the Suzuki and Ree groups are $q=2^{2a+1}$
or $3^{2a+1}$ as appropriate. Constants in a lower bound with
$\gg$ are absolute. Finite exceptions to a row, including derived
groups at the smallest parameters and the Tits group, may be
handled individually by taking the maximum of their finite ratios.
Sporadic groups are also a fixed finite set. We indicate below
why the small-field families of unbounded rank are covered
uniformly. Repeated descriptions of isomorphic groups can only
increase the type count.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
$D$ & lower bound for $\mu(D)$ &
multiple of $|D|$\\
\midrule
$\PSL_d(q)$ & $\gg q^{d-1}$ &
$q^{d(d-1)/2}\prod_{i=2}^d(q^i-1)$\\[3pt]
$\PSU_d(q)$ & $\gg q^{d-1}$ &
$q^{d(d-1)/2}\prod_{i=2}^d(q^i-(-1)^i)$\\[3pt]
$\PSp_{2r}(q)$ & $\gg q^{2r-1}$ &
$q^{r^2}\prod_{i=1}^r(q^{2i}-1)$\\[3pt]
$\Pa_{2r+1}(q)$ & $\gg q^{2r-1}$ &
$q^{r^2}\prod_{i=1}^r(q^{2i}-1)$\\[3pt]
$\Pa^\pm_{2r}(q)$ & $\gg q^{2r-2}$ &
$q^{r(r-1)}(q^r\mp 1)\prod_{i=1}^{r-1}(q^{2i}-1)$\\
\bottomrule
\end{tabular}
\caption{Classical inputs. The ranges are $d\ge2$ for linear
groups, $d\ge3$ for unitary groups, and $r\ge2,3,4$ in the last
three rows respectively. Take odd $q$ for odd orthogonal groups.
Small-rank isomorphisms allow these conventions.}
\label{tab:classical}
\end{table}

Here are checks on the exponents in Table~\ref{tab:classical}.
The linear case uses the projective point count apart from finite
exceptions. The large unitary dimensions have index of order
$q^{2d-3}$, and dimensions three and four give orders $q^3$ and
$q^4$ for the minimum index. For symplectic groups the infinite
exception to the projective formula at $q=2$ has index
$2^{r-1}(2^r-1)$. For odd orthogonal dimension at $q=3$ the
formula $3^r(3^r-1)/2$ suffices. In even dimension the generic
indices involve $(q^r\mp1)(q^{r-1}\pm1)/(q-1)$.
At $q=2$ the corresponding expressions
$2^{r-1}(2^r\mp1)$ with the appropriate signs, and the
special plus-type value at $q=3$, still give the last lower bound.
We need only a power lower bound uniform in the field and the
dimension. Central quotients in the
orders can be ignored because $a\mid b$ implies
$\sigma(a)\le \sigma(b)$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Family & $b$ & $a$ & factors in addition to $q^a$\\
\midrule
$G_2$ &5&6 &$q^6-1,\ q^2-1$\\
$ {}^2B_2$ &2&2 &$q^2+1,\ q-1$\\
$ {}^2G_2$ &3&3 &$q^3+1,\ q-1$\\
$ {}^3D_4$ &9&12 &$q^8+q^4+1,\ q^6-1,\ q^2-1$\\
$F_4$ &15&24 &$q^i-1,\ i=2,6,8,12$\\
$ {}^2F_4$ &10&12 &$q^6+1,\ q^4-1,\ q^3+1,\ q-1$\\
$E_6$ &16&36 &$q^i-1,\ i=2,5,6,8,9,12$\\
$ {}^2E_6$ &21&36 &$q^i-(-1)^i,\ i=2,5,6,8,9,12$\\
$E_7$ &27&63 &$q^i-1,\ i=2,6,8,10,12,14,18$\\
$E_8$ &57&120 &$q^i-1,\ i=2,8,12,14,18,20,24,30$\\
\bottomrule
\end{tabular}
\caption{Exceptional inputs. We use $\mu(D)\gg q^b$. Multiplying
$q^a$ by all the indicated factors gives a multiple of the order.
The finitely many exceptional parameters are treated separately.}
\label{tab:exceptional}
\end{table}

For example the $ {}^2E_6$ index in the minimum-index table is
\[
 (q^{12}-1)(q^6-q^3+1)(q^4+1)/(q-1),
\]
which has order $q^{21}$. For $E_8$ the expression is
\[
 (q^{30}-1)(q^{12}+1)(q^{10}+1)(q^6+1)/(q-1).
\]
Its degree in $q$ is $57$. These rather large powers provide
considerable slack for our purpose.

\subsection{Proof of the estimates}

\begin{proof}[Proof of Proposition~\ref{prop:simple}]
For the first assertion $\Out(\Alt(d))$ has order two except in
degree six, where it has order four. In a classical family of
dimension $d$ the diagonal automorphism factor is at most $d$
in the linear and unitary cases and at most four in the other
families. The field and graph factors have product at most a
constant times $f$, including triality and the twisted cases.
Thus $|\Out D|\ll (d+1)f$. Table~\ref{tab:classical} gives
$d\log q\ll \log(2\mu(D))$, and $f\le\log_2 q$. In the
exceptional families $|\Out D|\ll f$ and $q\ll\mu(D)$.
This proves the first assertion with room to spare.

For the second assertion note that
\[
 \sigma(q^a)=a f\ell \le a q ,
\]
because $f\le2^{f-1}\le\ell^{f-1}$. In the linear and unitary
families put $\epsilon=1$ and $-1$ respectively. Factoring once
gives
\[
 q^i-\epsilon^i=(q-\epsilon)
       (q^{i-1}+\epsilon q^{i-2}+\cdots+\epsilon^{i-1}).
\]
The second factor is positive and at most $2q^{i-1}$.
Lemma~\ref{lem:sigma} and $\sigma(1)=0$ bound the cost of this
factorization by $q+1+2q^{i-1}$. Summation gives
\[
 \sigma(|D|)\ll d^2 q + q^{d-1}\ll q^{d-1}.
\]
In the final comparison $d^2/q^{d-2}$ is bounded over $d\ge2$,
$q\ge2$. Splitting off $q-\epsilon$ prevents a loss of a full
factor of $q$ at the last index.

For the remaining classical groups we use
\[
       q^{2i}-1=(q^i-1)(q^i+1)
\]
to bound the cost of this term by $2q^i$. The extra factor
$q^r\mp1$ in even orthogonal dimension costs at most $q^r+1$.
Together the terms have cost $O(r^2q+q^r)=O(q^r)$, which is
sufficient by the ranges in Table~\ref{tab:classical}. In
Table~\ref{tab:exceptional} every individual displayed factor
is $O(q^b)$ except for $q^6-1$ in the $G_2$ row. There we
split it at $q^3$ as above. The number of factors and $a$ are
bounded. This proves \eqref{sigmasimple}.

For the count of types the linear family of dimension two
requires a distinction. If $q$ is prime the type is excluded.
Otherwise $q=\ell^f\ll x$ with $f\ge2$, so there are at most
\[
 \sum_{2\le f\le \log_2(Cx)}(Cx)^{1/f}
      \ll \sqrt x\log(2x)
\]
possibilities with an absolute $C$. For all remaining
positive-rank families in the tables, $q\ll\sqrt x$ and the
dimension parameter, when present, is $O(\log(2x))$. This gives
the asserted upper bound even by counting all integers in the
field range. The descriptions of rank one isomorphic to linear
dimension two were already included. Finite exceptions do not
affect any of the three conclusions.
\end{proof}

\begin{remark}
The prime $p$ in $\PSL_2(p)$ will later be charged with cost
$p-1$. For primes $p\ge13$ the index is $p+1$, the order is
$p(p-1)(p+1)/2$, and the outer automorphism group has order two.
These follow from the same sources. We will select only primes
above this small exceptional range.
\end{remark}

\section{A weighted bound for permutation groups}\label{sec:weight}

Composition length assigns unit weight to every simple factor.
Bounds for this invariant include the sharp results of Glasby,
Praeger, Rosa and Verret \cite{gprv}. We use weights that grow
with the minimum index. For a finite group $G$ put
\begin{equation}\label{wdef}
 w(G)=\sum_{D\text{ in }G,\ D\not\cong C_2}\mu(D),
\end{equation}
summing over a composition series, with multiplicity. The
Jordan--H\"older theorem shows that this is well defined.
If $N\trianglelefteq G$ then
\[
             w(G)=w(N)+w(G/N).
\]
In particular, passage to a quotient cannot increase the weight.
We will not assume monotonicity under arbitrary subgroups. For
any $G$ we have
\begin{equation}\label{wsmall}
                 w(G)\le |G|.
\end{equation}
Indeed the sum of the orders of a nonempty list of simple factors
is at most their product, by the argument in
Lemma~\ref{lem:sigma}. For the empty list the assertion also holds.

\subsection{Faithful actions of direct powers}

A group is called primitive in a permutation action if it is
transitive and the only invariant partitions are the discrete and
indiscrete ones. In a primitive group every nontrivial normal
subgroup is transitive, by taking its orbits. The following lower
bound is what we need from the structure of the nonabelian case.
We give a proof to keep track of the possible diagonal actions.

\begin{lem}\label{lem:direct}
Let $D$ be a nonabelian simple group and put $m=\mu(D)$.
If $D^k$ acts faithfully and transitively on $n$ points, $k\ge1$,
then
\[
                     n\ge km.
\]
\end{lem}
\begin{proof}
Let $U$ be a point stabilizer, of index $n$. It contains no
coordinate factor $D_i$, since any such factor would be normal
in $D^k$ and contained in every point stabilizer. Rearrange
the coordinates so that $U$ projects properly on the first $r$
and surjectively on each of the last $s=k-r$.

We claim that the projection $L$ onto the last $s$ coordinates
is a product of copies of $D$, each diagonally embedded, up to
automorphisms, on one block of a partition of these coordinates.
This is the subdirect product principle often called Scott's
lemma \cite{scott}. For completeness remove the last coordinate
and consider the kernel of the resulting projection. It is a
subgroup of the last $D$ normal under the last-coordinate image,
which is $D$. If it is $D$, the projection splits as a direct
product with this factor. Otherwise the last coordinate is a
surjective homomorphism from the preceding image onto $D$.
By induction that image is a product of copies of $D$. The
images of its factors are normal, commute pairwise and generate
$D$. Precisely one is $D$, the others are trivial, and on the
surjective factor the map is an isomorphism. This proves the
claim, starting with one coordinate. The empty projection is
interpreted as the trivial group.

Let $H$ be the projection of $U$ onto the first $r$ coordinates.
In a chain of successive projections of $H$, each kernel embeds
in a proper subgroup of $D$. Its order is smaller than $|D|$,
so $D$ occurs nowhere among its composition factors. This proves
the same assertion for $H$.

Project the kernel of $U\to H$ onto $L$, obtaining a normal
subgroup $K$ of $L$. The quotient $L/K$ is a quotient of $H$,
since the homomorphism from $U$ onto $L/K$ kills this kernel.
All composition factors of $L$ are $D$, so $L/K=1$. In
particular $U$ contains the whole projected diagonal product
with identities on the first $r$ coordinates. A singleton block
would imply $D_i\le U$ and is impossible. Thus $s=0$ or $s\ge2$,
and the number of diagonal blocks is at most $\lfloor s/2\rfloor$.

It follows that
\[
 |U|\le (|D|/m)^r |D|^{\lfloor s/2\rfloor},
 \qquad
 [D^k:U]\ge m^r |D|^{\lceil s/2\rceil}.
\]
For $r>0$ we have $m^r\ge rm$. For $s\ge2$, the existence of a
nontrivial proper subgroup gives $|D|\ge2m$, hence
$|D|^{\lceil s/2\rceil}\ge sm$. If both factors occur,
their product dominates their sum. These inequalities give
$n\ge(r+s)m$.
\end{proof}

\subsection{Reduction to primitive actions}

We record the induction with arbitrary nonnegative weights on
simple groups. This will also be used when the weights depend
on a set of primes fixed at the start of an induction. Write
$u(G)$ for the sum of the weights on the composition factors
of $G$.

\begin{lem}\label{lem:red}
To prove $u(G)\le C(n-1)$ on $G\le S_n$ by induction, it suffices
at each degree $n>1$ to treat primitive $G$. If a nontrivial
normal subgroup $N$ is transitive and $u(N)=0$, the bound
already follows from smaller degrees.
\end{lem}

\begin{proof}
For an orbit of size $a<n$, project onto the action on that
orbit. The image has degree $a$ and the kernel acts faithfully
on the remaining $n-a$ points. Their weights add and give at
most $C(n-2)$. If the group is transitive and imprimitive,
let there be $b$ blocks of size $a$, $a,b>1$. The image on the
blocks costs at most $C(b-1)$. Its kernel is a subgroup of
$S_a^b$. Projecting onto the first, then the first two, and
so on, gives $b$ successive kernels each isomorphic to a subgroup
of $S_a$. The total is bounded by
\[
            C(b-1)+b C(a-1)=C(ab-1).
\]
Finally if $N$ is transitive, $G=NG_x$ for each point $x$.
The quotient $G/N$ is a quotient of $G_x$, which acts faithfully
on the other $n-1$ points. If $u(N)=0$ this gives
$u(G)\le u(G_x)\le C(n-2)$.
\end{proof}

A minimal nontrivial normal subgroup $N$ is a direct product
of isomorphic simple groups. One way to see this is to take a
minimal nontrivial normal subgroup of $N$ and its conjugates
under $G$. Their product is $N$, and distinct ones centralize
each other. Select a maximal subfamily whose product is direct.
A remaining conjugate intersects this product trivially or is
contained in it by minimality, so the subfamily already generates
$N$. A normal subgroup of one direct factor is then normal in
$N$, proving simplicity by the same minimality. These elementary
facts also underlie the primitive group structure theory in
\cite{dm,lps}.

\begin{lem}\label{lem:affine}
Suppose $G$ is primitive with an abelian minimal normal subgroup
$N$. Then $N$ is regular of order $p^e=n$, and a point stabilizer
embeds in $\GL_e(p)$. Its permutation action on the lines in
$\F_p^e$ has degree $(n-1)/(p-1)$ and kernel of order dividing
$p-1$.
\end{lem}

\begin{proof}
The elementary abelian group $N$ is transitive. All its stabilizers
agree by commutativity, so they are trivial. Identifying points
with translations from a chosen origin identifies $G_x$ with a
subgroup of the linear automorphism group of $N$. Indeed its
conjugation action on $N$ determines its action on all points.
The lines partition the nonzero vectors into classes of size
$p-1$. A linear map fixing each line is diagonal in a basis.
Applying it to sums of pairs of basis vectors shows that all
diagonal entries agree. The same scalar conclusion holds in
dimension one.
\end{proof}

\begin{lem}\label{lem:out}
If $G$ is primitive and $N=D^k$ is a nonabelian minimal normal
subgroup, then $C_G(N)$ is either trivial or a regular group
isomorphic to $N$. In the latter case $N$ is regular as well.
Moreover
\[
       G/(N C_G(N))\ \hookrightarrow\ (\Out D)^k\rtimes S_k.
\]
\end{lem}

\begin{proof}
Any permutation centralizing a transitive group is determined by
the image of one point. Thus the centralizer acts freely. It is
normal, so if nontrivial it acts transitively. Now $N$ centralizes
this transitive group and is itself regular. Identifying $N$
with the left regular action identifies its full centralizer
with right translations. Since the centralizer in $G$ is already
transitive, it has all these translations.

Conjugation gives a homomorphism $G\to\Aut(N)$ with kernel
$C_G(N)$. The individual simple direct factors are exactly
the minimal normal subgroups of $N$. Indeed a nontrivial
projection of a normal subgroup to one coordinate yields by
commutators a nontrivial subgroup in that coordinate alone,
using the trivial center of $D$. Normality then gives the whole
factor. Automorphisms therefore permute factors and act by
individual automorphisms after undoing the permutation. Quotienting
by inner automorphisms gives the displayed embedding.
\end{proof}

\subsection{Proof of the linear bound}

\begin{theorem}\label{thm:weight}
There is an absolute constant $C_0$ such that every $G\le S_n$
satisfies
\[
                         w(G)\le C_0(n-1).
\]
For solvable $G$ one may take $C_0=4$, without any information
on nonabelian simple groups.
\end{theorem}

\begin{proof}
Use induction with Lemma~\ref{lem:red}. Degree one is immediate.
Choose $C_0\ge4$. In the primitive case take a minimal nontrivial
normal subgroup $N$.

In the abelian case of Lemma~\ref{lem:affine}, if $p=2$ its cost
is zero. If $p$ is odd, let $u=(n-1)/(p-1)\le(n-1)/2$.
Additivity, \eqref{wsmall} and induction give
\[
              w(G)\le ep+(p-1)+C_0(u-1).
\]
Here $ep\le p^e=n$, and $n-u\ge(n+1)/2$. Thus
$ep+p-1\le C_0(n-u)$ as required. This also proves the result
restricted to solvable groups, since subgroups and quotients
in the induction remain solvable.

For nonabelian $N=D^k$ put $m=\mu(D)$. Its cost is $km$.
Since its center is trivial the product with its centralizer is
direct. By Lemma~\ref{lem:out} its total cost including the
centralizer is at most $2km$. Projecting the remaining quotient
onto its factor permutation action gives a group of degree
$k<n$ by Lemma~\ref{lem:direct}. The remaining kernel in
$(\Out D)^k$ costs at most $k|\Out D|$ using \eqref{wsmall}
on successive projections. Choose $C_1$ with
$|\Out D|\le C_1m$ by Proposition~\ref{prop:simple}. Altogether
\[
      w(G)\le (2+C_1)km+C_0(k-1).
\]
Since $n-k\ge k(m-1)\ge 4km/5$, it suffices to fix
$C_0\ge 5(2+C_1)/4$ in addition to the earlier constraint.
\end{proof}

\section{Variation of an order}\label{sec:var}

The passage from the group to a list of consecutive differences
uses only existence of a composition series. No part of the
encoding algorithm constructs one.

\begin{theorem}\label{thm:var}
There is an absolute $C$ such that for $n\ge1$, $m\in\A_n$,
$y\ge2$ and any interval $I\subseteq [y,\infty)$,
\[
                    V_I(m)\le C n/y.
\]
\end{theorem}

\begin{proof}
Use a composition series of $G\le S_n$ with order $m$. Let
$d_1,\ldots,d_h$ be the degrees of the alternating factors of
degree at least five, including multiplicities. Write $a$ for the
number of factors of order two and $r$ for the product of the
orders of the remaining factors. We have
\begin{equation}\label{factor}
 m=2^{a-h}r\prod_{i=1}^h d_i!,
 \qquad
 \sum_i d_i\le C_0n,\qquad \sigma(r)\ll n.
\end{equation}
The last assertion uses Proposition~\ref{prop:simple} and
Theorem~\ref{thm:weight}, with the same contribution $p$ to
both costs for every odd cyclic prime-order factor. All factors
of order two are counted in $a$. Since $m\mid n!$, we have
$a\le v_2(n!)\le n$. Also $h\le C_0n/5$. The signed correction
$a-h$ affects only the coordinate at two. If present, that
coordinate is the first, and $y=2$. Its contribution to
variation is at most $a+h$. Subadditivity applied to the
valuation vectors in \eqref{factor} and
Lemmas~\ref{lem:sigma} and \ref{lem:factvar} now give the result.
\end{proof}

The same proof gives a bound for sublists of primes obtained by
deleting arbitrary coordinates in an interval. Alternatively,
deleting an entry of a list cannot increase its variation to the
final zero. We will use this to set aside small exceptional
sets of primes without charging them the full cost of recording
independent valuations.

\begin{cor}\label{cor:sublist}
Fix $a,b$ with $0<a<b<\infty$. Let $E_n$ be any set of
$o(Z)$ primes in $[aY,bY]$, chosen independently of the order.
Then
\[
 \log\#\{(v_p(m))_{p\in E_n}:m\in\A_n\}=o(Z).
\]
\end{cor}
\begin{proof}
The variation on the sublist is $O_a(Z)$, including the
last step to zero. Write each signed difference as its positive
part minus its negative part. This produces a nonnegative integer
vector of length $u=2|E_n|=o(Z)$ with sum at most $v=\lfloor C Z/a\rfloor$.
It determines the original list by taking suffix sums of the
differences. There are $\binom{u+v}{u}$ vectors, by adjoining
a slack variable. For $u\ne0$ their logarithmic count is at most
\[
             u\log\big(e(1+v/u)\big)=o(Z).
\]
The empty case contributes nothing.
\end{proof}

An estimate on sublists also explains one of the distinctions
between this argument and direct prime-by-prime coding. The
bound $m\mid n!$ by itself would allow a charge of order
$|E_n|\log Z$. When the exceptional subset has density tending to
zero with no available rate, this charge could exceed the scale
of the entire code.

\section{A code determined by the integer}\label{sec:code}

We describe the format in detail. For the word-length guarantee,
we will use both a fixed-length version and a version in which
the block lengths are transmitted. The latter does not require
a numerical constant from the classification.

\subsection{Coding a single list}

Suppose we are given $u$ nonnegative integer entries of sum at most
$v$. Both $u$ and $v$ are known to the decoder. Add a final
entry equal to the unused sum. Distributing $v$ identical units
among $u+1$ entries gives a bijection with subsets of size $u$
among $u+v$ positions, by recording the separators. Number
these subsets from zero in lexicographic order. This form of
enumerative coding goes back at least to the general scheme
in \cite{cover}. It uses
\begin{equation}\label{Luv}
           \ell(u,v)=\left\lceil \log_2\binom{u+v}{u}\right\rceil
\end{equation}
bits, and no bits when $uv=0$.

To compute the index, process the entries in order. If the current
remaining sum is $s$ and there are $k$ entries left before the
slack entry, the number of completions with this next entry
equal to $b$ is
\[
               \binom{s-b+k-1}{k-1},\qquad 0\le b\le s.
\]
Add these counts for all $b$ below the actual entry, then decrease
$s$ by the entry and $k$ by one. For inversion, subtract the
successive counts as long as the remaining index is at least
the next count. The first block containing the index fixes
the entry and leaves the index within the block. Both procedures
are polynomial in $u+v$ by Pascal's identity and the bound
$\binom{u+v}{u}\le2^{u+v}$. All logarithms used to allocate
bits in \eqref{Luv} can be replaced by integer bit lengths of
the count minus one, taking zero to have length zero here.

For a prime interval with $r$ relevant primes take $u=2r$.
For each prime, in increasing order, use two successive entries
holding
\[
             \max(e_i-e_{i+1},0),\quad \max(e_{i+1}-e_i,0).
\]
The decoder takes their difference. It recovers the valuations
by summing from the right, starting from zero. If both entries
in a pair are positive or a suffix sum is negative, the index
can be declared invalid. This encoding is injective on lists
with prescribed variation bound $v$.

\subsection{The full message}

Take the half-open intervals
\[
 I_y=[y,2y),\qquad y=2,4,8,\dots,\quad y\le n,
\]
and in each keep only primes up to $n$. They are computable by
trial division. Choose an integer $C$ as in
Theorem~\ref{thm:var}. Use $v_y=\lfloor Cn/y\rfloor$ and twice
the actual number of primes as $u_y$. Concatenate the blocks
in increasing order of $y$. The boundaries are determined by
$n$ alone. If $n=1$ there are no primes and the unique integer
is one.

The degree and integer suffice for encoding. Dividing the integer
successively by all primes through $n$ yields the valuations.
Its bit length is $O(n\log(n+2))$ on the promised inputs.
On inversion, reject a block index outside its range, or an
invalid list as above, or valuations exceeding those of $n!$.
One can return the default integer one in every invalid case.
For a valid list multiply the prime powers. Every intermediate
product divides $n!$. These steps give a total polynomial-time
decoder. In particular, no test of the existence of a subgroup
of a certain order is needed.

Here is a second implementation. Write the actual variation
of each block into a header using $\lceil\log_2(2n^2+1)\rceil$
bits. This suffices by the elementary bound $v_p(m)\le n$.
Then use the actual variation as $v$ in \eqref{Luv}. This
avoids using $C$ when coding and decoding a particular integer.
The header for all the blocks has length $O(\log^2(n+2))=o(Z)$.
This version has variable length, known after reading the header.
The first version gives the uniform list of indices for the
oblivious decoder. A single absolute $C$ can be fixed once
from the bounds of Sections~\ref{sec:simple}--\ref{sec:var}.
In particular, the exceptional groups there form a fixed
tabulated list and all their ratios can be bounded by their
orders or by the orders of their automorphism groups as applicable.
No constant depends on an input group.

\subsection{The length estimate and a tail estimate}

We prove a little more than is needed for
Theorem~\ref{thm:code}. Let $\pi(t)$ denote the number of primes
at most $t$. We use $\pi(t)\ll t/\log(2t)$ for $t\ge2$,
and later the prime number theorem, including the version for
fixed arithmetic progressions \cite{dav,mv}.

\begin{lem}\label{lem:entropy}
Suppose to each dyadic $y$ with $2\le y\le n$ correspond
nonnegative integers $u_y,v_y$ with
\[
    u_y\le C_2 y/\log(2y),\qquad v_y\le C_2 n/y ,
\]
for a fixed constant $C_2$. Then
\[
       \sum_y\ell(u_y,v_y)=O(Z).
\]
For $R\ge4$ fixed, the sum over $y$ with $y<Y/R$ or $y>RY/2$
is at most
\begin{equation}\label{tail}
      O\left(Z\frac{1+\log R}{R}\right)+o(Z)
\end{equation}
with implied constant depending only on $C_2$.
\end{lem}
\begin{proof}
The elementary estimate for a binomial coefficient gives, with
$s=\min(u,v)>0$,
\[
           \ell(u,v)\le 1+s\log_2\big(e(u+v)/s\big).
\]
Indeed $s!\ge (s/e)^s$ by integrating the logarithm. This upper
bound is nondecreasing in $u,v$ treated as real variables. For
fixed larger coordinate $t$ the derivative in $s$ of
$s\log(e(1+t/s))$ is $1+\log(1+t/s)-t/(s+t)>0$.
When a coordinate vanishes the length is zero.

For $y<n^{1/4}$ the total length is
$O(n^{1/4}\log(n+2))=o(Z)$ by bounding each coordinate by
$O(n)$. For the other scales put $\lambda=y/Y$.
The two bounds on the parameters become
\[
               u_y\le C_3 Z\lambda,\qquad
               v_y\le C_3 Z/\lambda
\]
for a common constant $C_3$. Replacing both by these upper
bounds is valid by monotonicity. For $2^j\le\max(\lambda,1/\lambda)
<2^{j+1}$, $j\ge 0$, the smaller bound is at most $C_3 Z2^{-j}$
and the ratio of the larger bound to the smaller one is below
$2^{2j+2}$. Thus this scale uses at most
\[
                 1+C_4 Z(j+1)2^{-j}
\]
bits. There are at most four scales for any $j$. Summing the
geometric series with a linear weight and the $O(\log n)$
rounding bits proves the first assertion. For the second,
retain only $j\ge\lfloor\log_2(R/2)\rfloor$. The tail of the
series starting at $j_0$ is $(2j_0+4)2^{-j_0}$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.15cm,y=.68cm,font=\small]
\draw[-{Stealth}] (-4,0)--(4.3,0) node[below] {$\log_2(y/Y)$};
\draw[-{Stealth}] (-3.8,-.25)--(-3.8,5.2);
\foreach \x in {-3,-2,-1,0,1,2,3}{
 \node[below] at (\x,0) {\x};
}
\draw[gray!45,densely dotted] (0,0)--(0,5);
\draw[sea,thick] (-3,1)--(3,4.6) node[above] {$u$};
\draw[warm,thick] (-3,4.6)--(3,1) node[above] {$v$};
\draw[ink,line width=1.6pt] (-3,1)--(0,2.8)--(3,1);
\fill[ink] (0,2.8) circle (2.1pt) node[above=3pt] {$Z$};
\end{tikzpicture}
\caption{The upper envelopes $Zy/Y$ and $ZY/y$ on logarithmic
axes, with a common constant suppressed. The smaller one controls
the binomial cost up to a factor growing linearly with the
distance from the crossing on this scale.}
\end{figure}

At $y$ near $Y$ the list contains order $Z$ primes, and even
the permissible sum of the absolute differences has order $Z$.
For example, if there are $r$ primes and the allowed variation
is $2r$, we use $\lceil\log_2\binom{4r}{2r}\rceil\le4r$ bits.
An independent binary field for each difference up to $2r$
would use order $r\log r$ bits. This distinction accounts for
the gain at the largest block.

Applying Lemma~\ref{lem:entropy} to the fixed-length code gives
the claimed length and polynomial-time computation of the
block boundaries. Starting instead with generators, compute the
order by a polynomial-time stabilizer chain algorithm
\cite{fhl,seress}. The successive orbit lengths multiply to
the order by orbit--stabilizer. Encoding this integer completes
the upper and algorithmic parts of Theorem~\ref{thm:code}.

\subsection{Central prime coordinates}\label{sec:central}

For fixed $R\ge4$ let
\[
 W=W_n(R)=\{p\text{ prime}: Y/R\le p\le RY\}.
\]
For any set $E$ of primes write $\rho_E(m)=(v_p(m))_{p\in E}$
in increasing order and $\rho_E(\mathcal U)$ for the image of
a set of integers. Use $E^c$ for the complementary set of
primes. For finite sets of positive integers we will often use
\begin{equation}\label{splitcoords}
 |\rho_E(\mathcal U)|\le|\mathcal U|
 \le |\rho_E(\mathcal U)|\,|\rho_{E^c}(\mathcal U)|.
\end{equation}
The second inequality is unique factorization. It does not
require the two lists of coordinates to be independent.

\begin{cor}\label{cor:tail}
There is an absolute constant $C_5$ such that
\[
  \limsup_{n\to\infty}\frac{\log|\rho_{W^c}(\A_n)|}{Z}
        \le \eta(R),\qquad
  \eta(R)= C_5\frac{1+\log R}{R}.
\]
The same bound holds for products of factorials of total argument
at most $2n$, after an absolute enlargement of $C_5$.
\end{cor}

\begin{proof}
Encode just the intervals with a prime outside $W$, retaining
the whole interval in the two possible boundary cases. Each
interval has $y<Y/R$ or $y> RY/2$. Apply
Lemma~\ref{lem:entropy}. For the factorial assertion use
Lemma~\ref{lem:factvar} on intervals through $n$, and add the
at most two dyadic intervals with $n<y\le 2n$. In each of the
last intervals variation is bounded by a constant, costing
$O(\log n)$ bits.
\end{proof}

Throughout the comparisons below $R$ is fixed before $n$
increases. Constants written $O_R$ and remainders written
$o_R$ may depend on $R$. An error $\eta(R)Z+o_R(Z)$,
where $\eta(R)\to0$, can be discarded in a final comparison of
two quantities independent of $R$ by taking limits in that order.

\section{The lower bound on trees}\label{sec:treelow}

For simple graphs the lower bound of Beals, Chang, Gasarch and
Tor\'an \cite[\S7]{bcgt} can be obtained by taking cycles of
distinct odd prime lengths at least five. If the chosen primes
have fixed sum, filling to $n$ vertices with isolated vertices
multiplies every order by the same factorial. Dividing by this
factorial and taking the odd part recovers the primes. We use a
related construction that works on trees.

\begin{lem}\label{lem:treebuild}
Let $d_1,\ldots,d_k\ge2$ be integers, $k\ge2$, and suppose
$1+\sum_i(d_i+1)\le n$. There is a tree of diameter four
whose automorphism order is
\[
           t!\prod_{i=1}^k d_i!\ \prod_{d} h_d!,
\]
where $t=n-1-\sum_i(d_i+1)$ and $h_d$ is the multiplicity of
$d$ in the list.
\end{lem}
\begin{proof}
Take a central vertex with $t$ leaf neighbors. Adjoin $k$
additional neighbors and give the $i$-th one $d_i$ leaf
children. The branches containing grandchildren give diameter
four, and the central vertex is its unique center. Any
automorphism permutes equal branches. For the branches with
$d$ leaf children, after the images of the $h_d$ branch
vertices are fixed, there are $(d!)^{h_d}$ choices of leaf
bijections. The $t$ leaves directly attached to the center
can be permuted freely.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.75cm,y=.95cm]
\tikzset{vertex/.style={circle,fill=ink,inner sep=2.2pt}}
\node[vertex] (o) at (0,0) {};
\foreach \x/\d in {-5/3,0/5,5/3}{
 \node[vertex,fill=sea] (v\x) at (\x,-1.45) {};
 \draw (o)--(v\x);
 \foreach \j in {1,...,\d}{
  \node[vertex] at ({\x+.86*(\j-(\d+1)/2)},-2.9) (w\x-\j) {};
  \draw (v\x)--(w\x-\j);
 }
}
\foreach \x in {-1,1}{
 \node[vertex,fill=warm] (l\x) at (\x,.75) {};
 \draw (o)--(l\x);
}
\end{tikzpicture}
\caption{Leaf counts $3,5,3$ and two direct leaves give order
$2!\,(3!)^2\,5!\,2!$. One factor of two exchanges the
identical branches, independently of the direct leaves.}
\end{figure}

Products of factorials of primes enjoy a special injectivity
property used in the Jordan--P\'olya literature
\cite{ddrv,sanna}. We recall the argument in a form that uses
only certain valuations.

\begin{lem}\label{lem:triangular}
If $E$ is a finite set of primes, the map
\[
  (a_p)_{p\in E}\longmapsto
  \rho_E\left(\prod_{p\in E}(p!)^{a_p}\right)
\]
is injective on nonnegative integer vectors.
\end{lem}
\begin{proof}
With primes in increasing order the coefficient matrix
$(v_p(q!))_{p,q\in E}$ is upper triangular with ones on its
diagonal. Equivalently, read the last multiplicity from the
last valuation and subtract the known contribution before moving
one prime down.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{thm:code}]
Fix a small constant $b>0$. There are $(2b+o(1))Z$ primes
at most $bY$, and the sum of these primes plus their number
is at most $(2b^2+o(1))n$. Take $2b^2<1$. Among the subsets
with at least two members, some value of $\sum(p+1)$ occurs
for at least
\[
               \frac{2^{(2b+o(1))Z}}{n+1}
\]
different subsets. Use each in Lemma~\ref{lem:treebuild}.
There are no repeated nontrivial branches, and $t!$ is
constant across the chosen family. The orders are pairwise
distinct by Lemma~\ref{lem:triangular}. Taking logarithms gives
$\log T_4(n)\gg Z$ since $\log n=o(Z)$. Binary strings of
length at most $L$ have total count $2^{L+1}-1$. A decoder
given only $n$ and the string must receive different strings
for different orders. This proves the assertion for arbitrary
variable-length encodings as well.
\end{proof}

\section{A sharper composition-factor inequality}\label{sec:selected}

The factor $C_0$ in Theorem~\ref{thm:weight} would be too costly
for comparing counts at the \emph{same} degree. We now charge
only certain simple groups. The following selection rule is
independent of the subsequent choice of $W$.

\begin{definition}
A set $E$ of primes at least $13$ is admissible if
\[
                  q\nmid p-1\qquad(p,q\in E).
\]
Fix an integer $d_0\ge9$. Give the following simple groups
the indicated weights,
\begin{equation}\label{weightsharp}
\begin{array}{c|c|c}
 D & \text{condition} & u(D)\\
\hline
 C_p & p\in E &p-1\\
 \PSL_2(p)& p\in E &p-1\\
 \Alt(d)& d\ge d_0 &d-1 .
\end{array}
\end{equation}
All others get zero. Sum on composition factors to define $u(G)$.
\end{definition}

There are no isomorphism ambiguities in the display. Indeed the
cyclic factors are abelian. The orders of the indicated linear
groups strictly increase with $p$, and if one of them were
isomorphic to $\Alt(d)$ we would have $d=p+1$ by the minimum
indices. Their orders at this $d$ are different for $p\ge13$.

\begin{theorem}\label{thm:selected}
For every admissible $E$, every $d_0\ge9$ and every faithful
permutation group $G$ of degree $n\ge1$,
\begin{equation}\label{onebudget}
                        u(G)\le n-1.
\end{equation}
\end{theorem}

\begin{proof}
Fix $E,d_0$ throughout the induction, without changing them
when the degree drops. By Lemma~\ref{lem:red} with $C=1$ we
may assume $n>1$, $G$ primitive and a minimal normal subgroup
$N=D^k$ with $u(D)>0$. Otherwise the assertion follows from
the induction hypothesis. There are two kinds of $N$ left.

\smallskip
\noindent\emph{Elementary abelian case.}
Suppose $D=C_p$, $p\in E$, and write $e=k$, so $n=p^e$.
The kernel of the line action in Lemma~\ref{lem:affine}
has order dividing $p-1$. Its composition factors are cyclic
of prime orders dividing $p-1$ and all have zero weight by
admissibility. The image has degree $v=(p^e-1)/(p-1)<n$.
Thus
\[
             u(G)\le e(p-1)+v-1.
\]
If $e=1$ the right side is precisely $n-1$. If $e\ge2$,
then $e(p-1)\le n-v$. To check this directly, $v\le n/(p-1)$
and
\[
    \frac{e(p-1)}{p^e}\le\frac{e}{p^{e-1}}
         \le\frac{2}{p}\le 1-\frac{1}{p-1}.
\]
The middle inequality follows since $e/p^{e-1}$ is decreasing
for $e\ge2$ and $p\ge13$.

\smallskip
\noindent\emph{Nonabelian case.}
Write $m=\mu(D)$, so $u(D)\le m-1$. The outer automorphism
groups of all the selected nonabelian types have order two.
Any subgroup of their direct product has weight zero, since
every composition factor has order two. Lemma~\ref{lem:out}
therefore bounds the contribution of $G/(N C_G(N))$ by
$k-1$, using induction on the degree $k$.

If $C_G(N)=1$, the resulting bound is
\[
            k(m-1)+(k-1)=km-1\le n-1
\]
by Lemma~\ref{lem:direct}. If $C_G(N)\ne1$, $N$ is regular and
$n=|D|^k\ge(2m)^k\ge2km$. The two regular groups together
contribute at most $2k(m-1)$. Adding $k-1$ gives at most
$n-1$ here too.
\end{proof}

\begin{example}[Why delete edges in the prime set?]
For a prime $p$ the affine group of the line has degree $p$,
with a normal $C_p$ and cyclic complement of order $p-1$.
The normal subgroup alone uses the entire $p-1$ in
\eqref{onebudget}. Including even one other cyclic factor of
positive weight from the complement would violate that bound.
For example $13\mid53-1$. This calculation explains the
direction of the divisibility condition. We will also exclude
neighbors coming from $p+1$ for a separate reason, namely the
order formula for $\PSL_2(p)$.
\end{example}

\begin{remark}
For solvable $G$ the proof of Theorem~\ref{thm:selected} needs
only the elementary abelian case. For general groups the
minimal normal subgroups of types receiving weight zero need
no description whatsoever beyond being transitive in a primitive
action. This makes the estimate insensitive to the number of
unselected factors at that stage of the argument.
\end{remark}

\section{Removing exceptional prime coordinates}\label{sec:remove}

We will keep almost all of the central primes in $W$. On the
ones kept, the cyclic and linear factors charged in
\eqref{weightsharp} contribute the same valuations. There are
two potential difficulties. A prime in a neighbor of a much
larger prime may lie in $W$, and there are simple groups of Lie
type in many ranks. We treat the two errors differently.

\subsection{Primes in neighbors of primes}

We first record a weak sparsity statement. Its proof uses the
prime number theorem only in fixed progressions. No estimate
for a growing modulus or quantitative prime-pair conjecture is
required.

\begin{lem}\label{lem:pairs}
For any fixed positive integer $j$ and $\delta\in\{-1,1\}$,
\[
 \#\{p\le x:p\text{ and }jp+\delta\text{ are prime}\}
                        =o(x/\log x).
\]
\end{lem}
\begin{proof}
Fix $H$ and let $D$ be the product of the odd primes $\ell\le H$
with $\ell\nmid j$. Apart from a bounded number of $p$ for
which one of the two primes is at most $H$, $p$ must lie
in a unit class modulo $D$. At each $\ell\mid D$ exactly one
of the $\ell-1$ unit classes makes $jp+\delta$ divisible by
$\ell$. By the Chinese remainder theorem the fraction of
permissible unit classes is
\[
                         \prod_{\ell\mid D}
                         \left(1-\frac{1}{\ell-1}\right).
\]
For fixed $H$, the prime number theorem in arithmetic
progressions \cite{dav,mv} gives this product as an upper bound
on the limiting upper proportion among primes. Let $H$ tend to
infinity. The sum of reciprocals of primes diverges, and finitely
many excluded primes do not affect the divergence.
\end{proof}

Fix $R\ge4$ and a second constant $B>R$. We will let $B$
increase only after taking limits in $n$. Define
\begin{align}
 D_n&=\{p\in W: p\mid \ell-1\text{ or }p\mid\ell+1
           \text{ for some prime }\ell\le BY\},\label{Dset}\\
 E_n&=W\setminus D_n. \label{Eset}
\end{align}
If $p\in D_n$, the relation is $\ell=jp\pm1$ with
$1\le j\le BR+1$ for large $n$. Apply Lemma~\ref{lem:pairs}
at $x=RY$, with this finite list of $j$. Since $Y/\log Y\sim 2Z$,
\begin{equation}\label{removed}
                         |D_n|=o_{R,B}(Z).
\end{equation}
Thus $E_n$ is admissible for large $n$, since all primes in $W$
are then at least $13$ and $RY<BY$. Corollary~\ref{cor:sublist}
shows that the deleted coordinates have only
$\exp(o_{R,B}(Z))$ possibilities. We have imposed the stronger
exclusion involving $BY$ in \eqref{Dset} so that a linear
factor with prime parameter just beyond $W$ will also be harmless.

\subsection{The sparse nonabelian types}

Consider the nonabelian simple factors of $G$ excluding alternating
groups and the $\PSL_2(\ell)$ for primes $\ell\ge13$.
The few linear groups with smaller prime parameters can be treated
among the remaining types, assigning any alternating isomorphs
to the alternating list first. Write $\mathcal R(G)$ for the
multiset of remaining types.

\begin{lem}\label{lem:rare}
The number of possibilities for $\mathcal R(G)$ over all
$G\le S_n$ is $\exp(o(Z))$.
\end{lem}
\begin{proof}
For $\mu(D)\le n^{2/3}$ there are $O(n^{1/3}\log n)$
eligible types by Proposition~\ref{prop:simple}. Each
multiplicity is at most $C_0n$ by Theorem~\ref{thm:weight}.
The logarithm of the count of these submultisets is
$O(n^{1/3}\log^2 n)$. For larger $\mu(D)$ there are at most
$C_0 n^{1/3}$ occurrences in total, again by
Theorem~\ref{thm:weight}. All come from the list up to
$\mu(D)\le C_0 n$, of polynomial cardinality. Even an ordered
list of them, with its length specified, costs only
$O(n^{1/3}\log n)$ bits. These estimates are $o(Z)$.
\end{proof}

This argument records the whole product of the orders of the
remaining factors if desired. In particular, there is no need
to restrict which of their prime divisors can fall in $W$.

\subsection{The largest linear parameters}

Let $U$ be the product of the orders of the composition factors
isomorphic to $\PSL_2(\ell)$ for primes $\ell> BY$.
The weight of each such factor is $\ell+1$, so there are at most
$C_0 n/(BY)= C_0 Z/B$ occurrences, with $\ell\le C_0 n$.
The order of each is at most $(C_0n)^3$. For $n$ large
depending on $R$, $Y/R>n^{1/3}$, and hence
\[
            \sum_{p\in W} v_p(|\PSL_2(\ell)|)
              \le\frac{3\log(C_0n)}{\log(Y/R)}\le 12.
\]
Thus the sum of the coordinates of $\rho_W(U)$ is at most
$12C_0 Z/B$. There are $O_R(Z)$ coordinates. The stars and
bars estimate with the smaller parameter now equal to the sum
bound gives
\begin{equation}\label{large}
 \limsup_{n\to\infty}\frac{\log\#\{\rho_W(U)\}}{Z}
       \ll_R \frac{1+\log B}{B}
\end{equation}
as $B\to\infty$. The set in this formula ranges over all
products arising from subgroups in degree $n$. The implicit
constant is independent of $B$. The estimate uses the number
of large prime divisors of each order. A separate name for
every large parameter would introduce an unwanted logarithm.

\subsection{What is left on the selected coordinates}

For $E=E_n$ of \eqref{Eset}, apply Theorem~\ref{thm:selected}
with $d_0=\lceil Y/R\rceil$. On $E$ the possible contributions
to the valuation list are as follows.
\begin{enumerate}
\item Cyclic factors give one unit at $p$ for each selected
$C_p$. The other cyclic factors give zero.
\item Alternating factors $\Alt(d)$ for $d\ge d_0$ give the
valuations of $d!$, since $2\notin E$. Those of smaller
degrees give zero.
\item For a linear factor $\PSL_2(\ell)$ with prime
$13\le\ell\le BY$, neither neighbor $\ell-1,\ell+1$ has a
prime divisor in $E$. Its contribution is one unit at
$\ell$ if $\ell\in E$, and zero otherwise.
\item The residual products are covered by
Lemma~\ref{lem:rare} and \eqref{large}.
\end{enumerate}
Consequently the first three contributions are the projection
of a product $m$ of primes and factorials with arguments all
at least $Y/R$. If the arguments, with multiplicity, are
$z_1,\ldots,z_k$, then
\begin{equation}\label{budgetsharp}
 \sum_{i=1}^k(z_i-1)\le n-1,\qquad
 k\le\frac{n-1}{Y/R-1}\le 2R Z,\qquad
 \sum_i z_i\le n+2R Z
\end{equation}
for all sufficiently large $n$. We call $z_i$ an argument of
a prime factor when that factor is the prime $z_i$ itself.
One unit of cost was saved on every argument. The next step
will make room for this difference within degree $n$.

\section{From prime coordinates to planar graphs}\label{sec:planar}

Two simple graph constructions carry the intermediate products.
We formulate a counting lemma that permits a small excess in the
sum of the arguments. Enumeration of distinct values is
particularly convenient here. There is no need for uniqueness
of a presentation by primes and factorials.

\subsection{Small changes of budget}

\begin{lem}\label{lem:trim}
Fix $R\ge4$, $C'>0$. Suppose a prime and factorial list has all
arguments at least $Y/R$ and sum at most $n+C' Z$. For any
fixed $C''>0$ one can remove at most one argument so that the
remaining sum is at most $n-C''Z$ for all sufficiently large $n$.
Over all such lists the deleted contributions have $O(n)$ possible
integer values. The empty deletion is allowed.
\end{lem}
\begin{proof}
The ratio of the least possible argument to $Z$ is at least
$(\log n)/R$, which eventually exceeds $C'+C''$. A deletion
is needed only if the list is nonempty. Every argument is at
most $n+C'Z\le 2n$, and the type is one of two kinds.
\end{proof}

\begin{prop}\label{prop:mixedlog}
The counts in \eqref{mixed} satisfy
\[
 \log A(n)=\log M(n)+o(Z),\qquad
 \log S(n)=\log Q(n)+o(Z).
\]
\end{prop}
\begin{proof}
For the first equality we already have $M(n)\le A(n)$.
Use \eqref{splitcoords} on $W$ and then on its partition into
$E_n,D_n$. With fixed $R,B$, \eqref{budgetsharp} and
Lemma~\ref{lem:trim} give
\[
 \#\{\rho_{E_n}(m)\}\le O(n) M(n)
\]
for the first three contributions above. Specifying the removed
argument, if any, and the remaining integer determines the
projection. The other contributions are added coordinatewise.
The number of vector sums is at most the product of the
numbers of possible summands. By Lemma~\ref{lem:rare},
\eqref{large}, \eqref{removed}, Corollary~\ref{cor:sublist} and
Corollary~\ref{cor:tail} we obtain
\begin{equation}\label{twoerrors}
 \limsup_{n\to\infty}
 \frac{\log A(n)-\log M(n)}{Z}
 \le \eta(R)+O_R\left(\frac{1+\log B}{B}\right).
\end{equation}
First send $B$ to infinity and then send $R$ to infinity.
The left side is independent of both. For a solvable subgroup
only the cyclic factors occur, so the same proof gives the upper
bound with $Q(n)$. In this case one can simply take $B=2R$
and omit \eqref{large}. For the reverse bound realize any
product of primes of sum at most $n$ by a direct product of
cyclic groups on disjoint blocks. This group is abelian.
\end{proof}

In the solvable assertion just proved, the tail estimate and
the sublist estimate can also be obtained without classification.
Indeed $a=v_2(|G|)\le n$, and the other primes contribute
$\sum_{p>2}p v_p(|G|)=w(G)\le 4(n-1)$ for solvable $G$.
Lemma~\ref{lem:sigma} alone gives the necessary variation bound.

\subsection{A graph with a universal vertex}

Here and below the cone on a graph is formed by adjoining one
new vertex adjacent to every old vertex. Fix $W=W_n(R)$ and
let $\mathcal L$ be any family of prime and factorial lists as
in Lemma~\ref{lem:trim}. Write $m(L)$ for the value of a list.
\begin{lem}\label{lem:graphcover}
Suppose every $L\in\mathcal L$ has at most $2RZ$ arguments,
has all arguments at least $Y/R$ and has sum at most $n+C'Z$.
Then, with $R,C'$ fixed and $n$ sufficiently large,
\[
       \#\{\rho_W(m(L)):L\in\mathcal L\}
                       \le O(n^2) P(n).
\]
\end{lem}

\begin{proof}
First use Lemma~\ref{lem:trim} with $C''=2R+4$. Record
the deleted factor or one for no deletion. For each remaining
prime $p$ take a cycle on $p$ vertices. For each remaining
factorial $d!$ take a star on $d+1$ vertices with $d$ leaves.
The extra star centers cost at most $2RZ$ vertices in all.
Adjoin isolated vertices until there are $n-1$ vertices.
The number $t$ of these vertices is at least two for large $n$.
Take the cone.

The disjoint union before coning is outerplanar. Explicitly one
can put its components in disjoint successive arcs of a circle,
draw each cycle on its vertices in circular order and draw the
edges of a star as a fan in its portion of the disk. The cone
edges can be drawn in the other hemisphere on the sphere. This
is a planar embedding. The new vertex is the only universal
vertex since the base has at least two isolated vertices, and
the diameter is two. Its automorphisms therefore coincide, on
the old vertices, with the automorphisms of the disjoint union.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.83]
\tikzset{v/.style={circle,inner sep=2pt,fill=ink}}
\node[v,fill=warm] (o) at (.47,2.4) {};
\foreach \j in {1,...,5}{
 \node[v] (c\j) at ({-4+1.05*cos(72*\j+18)},{1.05*sin(72*\j+18)}) {};
 \draw[sea!40] (o)--(c\j);
}
\draw[thick] (c1)--(c2)--(c3)--(c4)--(c5)--cycle;
\node[v] (s) at (0,.3) {};
\draw[sea!40] (o)--(s);
\foreach \j in {-2,-1,0,1,2}{
 \node[v] (l\j) at ({.68*\j},-1) {};
 \draw[sea!40] (o)--(l\j);
 \draw[thick] (s)--(l\j);
}
\foreach \j in {1,2,3}{
 \node[v] (i\j) at ({2.5+.85*\j},-.3) {};
 \draw[sea!40] (o)--(i\j);
}
\node at (-4,-1.8) {$2p$};
\node at (0,-1.8) {$d!$};
\node at (4.2,-1.8) {$t!$};
\end{tikzpicture}
\caption{The three types of components in the base of a cone.
Light edges indicate the universal vertex. The drawing shows
incidence. In a planar embedding the light edges run on the
other side of the boundary circle.}
\end{figure}

Write $a_p$ for the number of cycles of length $p$ and $b_d$
for the number of stars with $d$ leaves. All relevant arguments
are at least five. Each cycle has $2p$ automorphisms, by
choosing the image of a vertex and one of its neighbors, and
each star has $d!$. Different component types are nonisomorphic.
The exact order of the cone is
\begin{equation}\label{cone}
 t!\ \prod_p (2p)^{a_p} a_p!
       \prod_d (d!)^{b_d} b_d! .
\end{equation}
Every multiplicity is at most $2RZ<Y/R$ once $\log n>2R^2$.
Thus none of the factorials of multiplicities contributes on
$W$. The powers of two are also invisible there. The projection
of the original product is recovered from the order by
subtracting $\rho_W(t!)$ and adding the projection of the
deleted factor. The two auxiliary data have at most $O(n^2)$
possibilities, even if the list became empty. This proves the
inequality.
\end{proof}

\begin{proof}[Proof of \eqref{maincomparison}]
For $m\in\M_n$ choose any representation of cost at most $n$.
Removing all arguments below $Y/R$ preserves the projection on
$W$. At most $RZ$ arguments remain. Lemma~\ref{lem:graphcover}
and Corollary~\ref{cor:tail}, with $\M_n\subseteq\A_n$, give
\[
 \limsup_{n\to\infty}\frac{\log M(n)-\log P(n)}{Z}\le\eta(R).
\]
Send $R$ to infinity. Since $P(n)\le B(n)\le A(n)$, the first
part of Proposition~\ref{prop:mixedlog} establishes all three
comparisons. Finally $G\cap\Alt(n)$ has index one or two in
$G$, so $A^+(n)\le A(n)\le2A^+(n)$.
\end{proof}

\subsection{An arithmetic description on a fixed window}

For each fixed $R$ let $H_R(n)$ be the cardinality of the following
set of integer vectors indexed by $p\in W$,
\begin{equation}\label{floor}
 \left(a_p+\sum_{j=1}^k\left\lfloor\frac{d_j}{p}\right\rfloor
 \right)_{p\in W},
 \qquad
  \sum_{p\in W}p\,a_p+\sum_j d_j\le n.
\end{equation}
Here $a_p$ are nonnegative integers and $d_j\ge \lceil Y/R\rceil$
are integers. Either list may vanish. This definition counts
distinct vectors under a system of elementary floor functions.
For all sufficiently large $n$ depending on $R$, one has
\[
                      H_R(n)=|\rho_W(\M_n)|.
\]
Indeed $p^2\ge n\log n/R^2>n$, so \eqref{legendre} has only
the first term, and arguments outside the specified ranges that
were omitted give zero. Hence
\begin{equation}\label{floorest}
 0\le\limsup_{n\to\infty}
       \frac{\log A(n)-\log H_R(n)}{Z}
                      \le \eta(R)
\end{equation}
by Proposition~\ref{prop:mixedlog} and the tail estimate.
The inequality also holds with $A$ replaced by $M$.

The central vectors expose the collisions in a proposed product
formula. For example on a window consisting of primes above
$d/2$ with largest prime at most $d$, the vector of $d!$ is
all ones. It may equally be obtained from one unit at every
prime, if the budget permits. The number of prescriptions in
\eqref{floor} can therefore be larger than the count of vectors.
Our comparison does not assume a bound on the number of
prescriptions of an individual vector.

\section{Trees and the factorial budget}\label{sec:tree}

The upper bound for trees also needs the coefficient one in a
degree estimate. Here the appropriate quantity is the sum
of arguments minus one for a product representation of the
order. We first prove the bound for rooted trees.

\begin{lem}\label{lem:treeweight}
A rooted tree on $n$ vertices has root-preserving automorphism
order equal to a product $\prod_i d_i!$ with $d_i\ge2$ and
\[
                        \sum_i(d_i-1)\le n-1.
\]
For an unrooted tree this holds for its full automorphism order
as well.
\end{lem}

\begin{proof}
For the rooted case use induction on $n$. A single root gives
the empty product. Partition the child branches by rooted
isomorphism type. Suppose type $j$ has $m_j$ copies with $s_j$
vertices each and automorphism order $u_j$ preserving the child
root. Then
\[
       n=1+\sum_j m_j s_j,\qquad
       |\Aut_{\rm root}|=\prod_j m_j!\,u_j^{m_j}.
\]
The factor $m_j!$ follows by permuting the branches arbitrarily,
each branch isomorphism having $u_j$ choices once the target
branch is given. By induction the cost is at most
\[
       \sum_j\big((m_j-1)+m_j(s_j-1)\big)
       =\sum_j(m_j s_j-1)\le n-1.
\]
Terms $1!$ cost zero and may be omitted.

For an unrooted tree, repeatedly remove all leaves when more
than two vertices remain. The last vertex or last edge is
invariant under every automorphism. A last vertex gives the
rooted result. A last edge divides the tree into two rooted
trees of sizes $s_1,s_2$, rooted at its ends. Their internal
automorphism orders multiply, with a factor of $2!$ exactly
when the rooted halves are isomorphic. The total cost is at
most $(s_1-1)+(s_2-1)+1=n-1$.
\end{proof}

\begin{proof}[Proof of \eqref{treecomparison}]
Start with the order of a tree on $n$ vertices. Use
Lemma~\ref{lem:treeweight} and suppress arguments $d_i<Y/R$.
The projection on $W$ is unchanged. Exactly as in
\eqref{budgetsharp}, there are at most $2RZ$ remaining arguments
and the sum is at most $n+2RZ$. Remove at most one more argument
by Lemma~\ref{lem:trim}. The projection can be recovered from a
member of $\calF_n$ and one of $O(n)$ extra choices. By
Corollary~\ref{cor:tail} this gives
\[
 \limsup_{n\to\infty}\frac{\log T(n)-\log F(n)}{Z}
                      \le \eta(R).
\]

Conversely choose one presentation of each member of $\calF_n$
and omit the same small arguments. The number left is at
most $RZ$. Apply Lemma~\ref{lem:trim} to leave spare room of
$(R+4)Z$. If fewer than two arguments survive, the initial
window vector is one of $O(n^2)$ possibilities, since it is
described by at most two factorials of arguments at most $n$.
Otherwise Lemma~\ref{lem:treebuild} applies, with $RZ$ extra
centers at most and a single root. The equal-branch factorials
have arguments at most $RZ<Y/R$ and are invisible on $W$.
From the resulting order, the number of direct leaves and
the deleted argument, one recovers the projection. Thus
\[
      |\rho_W(\calF_n)|\le O(n^2)(1+T_4(n)).
\]
Use Corollary~\ref{cor:tail} again and $T_4(n)\ge1$ for
$n$ large. Since $T_4(n)\le T(n)$, sending $R$ to infinity
proves both assertions.
\end{proof}

The coefficient of $d_i$ in this argument matters. Replacing
each star by a gadget of size $2d_i$ would only compare
different degrees. The expense of one extra center per branch
is harmless precisely because we use only the central prime
coordinates and all retained arguments are large.

\section{Prime partitions and solvable groups}\label{sec:solvable}

The order of a cyclic group of prime order is a single part.
Multiple equal parts need independent actions if the order is
to contain the corresponding prime power. In $\calP_n$
the multiplicities are unrestricted. Unique factorization gives
the exact identity
\begin{equation}\label{primecount}
 Q(n)=\#\{(a_p):a_p\in\Z_{\ge0},\ \sum_p p a_p\le n\}.
\end{equation}
Only finitely many coordinates of such a vector are nonzero.
The right side is the cumulative number of partitions into primes.
The theory of partitions into prescribed parts goes back to Hardy
and Ramanujan \cite{hr} and includes the asymptotic methods of
Roth and Szekeres \cite{rs}. Vaughan \cite{vaughan} gives a much
more precise result for the exact prime partition count. We
include a proof of the logarithmic equivalent in a restricted
form that will let us realize the lower bound on planar graphs
with solvable group.

\subsection{The prime measure after rescaling}

For $0<a<b<\infty$ and a continuous function $f$ on $[a,b]$,
the prime number theorem yields
\begin{equation}\label{pnt}
       \frac{1}{Z}\sum_{aY\le p\le bY}f(p/Y)
                        \longrightarrow 2\int_a^b f(x)\,dx .
\end{equation}
Indeed $\pi(uY)/Z\to2u$ for fixed $u>0$ since
$\log Y\sim(\log n)/2$. The convergence for step functions
follows by subtraction of endpoints, and upper and lower step
approximations prove the assertion.

Fix $t>0$ and define
\[
 f_t(x)=-\log(1-e^{-tx}),\qquad
 g_t(x)=\frac{x}{e^{tx}-1}.
\]
Then
\begin{equation}\label{pressure}
 2\int_0^\infty f_t(x)\,dx=\frac{\pi^2}{3t},\qquad
 2\int_0^\infty g_t(x)\,dx=\frac{\pi^2}{3t^2}.
\end{equation}
Expand $f_t$ as $\sum_{j\ge1}e^{-jtx}/j$, and $g_t$ as
$x\sum_{j\ge1}e^{-jtx}$. In both cases termwise integration
is valid by nonnegativity and gives a constant times
$\sum_{j\ge1}j^{-2}=\pi^2/6$.

\begin{lem}\label{lem:unbounded}
The sum in \eqref{pnt} for $f_t$ may be extended to all primes,
with the integral extended to $(0,\infty)$.
\end{lem}
\begin{proof}
For $0<x\le1$ we have $f_t(x)\le C_t+\log(1/x)$ by concavity
of $1-e^{-tx}$. Primes $p<\sqrt Y$ give a total
$O_t(\sqrt Y\log Y)=o(Z)$. In
\[
        2^{-j-1}Y<p\le 2^{-j}Y,\qquad p\ge\sqrt Y,
\]
there are $O(2^{-j}Z)$ primes by $\pi(u)\ll u/\log(2u)$,
and the summand is $O_t(j+1)$. The series tail tends uniformly
to zero after division by $Z$. For $x\ge1$, $f_t(x)\ll_t e^{-tx}$.
In $jY\le p<(j+1)Y$, $j\ge1$, the sum is
$O_t((j+1)Ze^{-tj})$. Its normalized tail also tends to zero.
Apply \eqref{pnt} between the two cutoffs.
\end{proof}

\subsection{Upper bound and a restricted lower bound}

\begin{prop}\label{prop:prime}
One has
\[
                         \log Q(n)\sim cZ.
\]
More precisely, given $\gamma>0$, one can fix constants
$0<a<b<\infty$, a positive integer $L$ and $\delta>0$ so that
for all sufficiently large $n$ at least
$\exp((c-\gamma)Z)$ different vectors in \eqref{primecount}
satisfy simultaneously
\[
 \begin{split}
 &a_p=0\quad\text{unless }aY\le p\le bY,\qquad
 0\le a_p\le L,\\
 &\hspace{38mm}\sum_p p a_p\le(1-\delta)n .
 \end{split}
\]
\end{prop}
\begin{proof}
For the upper bound, weight a vector of total cost $K$ by
$\exp(-tK/Y)$ for fixed $t>0$. Every admissible vector
has weight at least $\exp(-tZ)$. Summing over all vectors,
\[
 Q(n)\le e^{tZ}\prod_{p}(1-e^{-tp/Y})^{-1}.
\]
Finite partial products suffice first, and their logarithms
converge for fixed $n$ by exponential decay. By
Lemma~\ref{lem:unbounded} and \eqref{pressure},
\[
            \limsup\frac{\log Q(n)}{Z}
               \le t+\frac{\pi^2}{3t}.
\]
The minimum is $2\pi/\sqrt3$ at $t_*=\pi/\sqrt3$.

To prove the lower bound take $t>t_*$, initially fixed. For
$aY\le p\le bY$ let the random variables $A_p$ be independent
with probabilities
\[
 \pr(A_p=j)=
 \frac{e^{-tj p/Y}}{\sum_{i=0}^L e^{-ti p/Y}},
                 \qquad j=0,\ldots,L .
\]
For the other primes put $A_p=0$. Define
\begin{align*}
 f_{t,L}(x)&=\log\left(\sum_{j=0}^L e^{-tjx}\right),\\
 g_{t,L}(x)&=x\,\frac{\sum_{j=0}^L j e^{-tjx}}
                         {\sum_{j=0}^L e^{-tjx}},\\
 \mathcal Z_n&=\prod_{aY\le p\le bY}\sum_{j=0}^L e^{-tj p/Y},\qquad
 K=\sum_p p A_p .
\end{align*}
Formula \eqref{pnt} gives
\[
 \frac{\log \mathcal Z_n}{Z}\longrightarrow
    f=2\int_a^b f_{t,L}(x)\,dx,\qquad
 \frac{\ex K}{n}\longrightarrow
    g=2\int_a^b g_{t,L}(x)\,dx .
\]
As $L\to\infty$ the integrands converge on $[a,b]$ to $f_t,g_t$.
For $g_{t,L}$ the mean increases with $L$ because each new
possible value is larger than all previous values. Hence $g$
is bounded above by $\pi^2/(3t^2)<1$. Extending the endpoints
and taking $L$ sufficiently large, $f+tg$ can be made as close
as desired to $2\pi^2/(3t)$. In turn this tends to $c$ as
$t$ decreases to $t_*$. Choose $t,a,b,L$ in this order of
approximation so that $f+tg>c-\gamma/2$.

Since the $A_p$ are independent and at most $L$, the variance
of $K$ is at most
\[
       L^2 b^2Y^2\pi(bY)=O_{b,L}(Y^2 Z)=o(n^2).
\]
Fix $0<\epsilon<\min(g,1-g)$ with $t\epsilon<\gamma/4$.
The event $(g-\epsilon)n\le K\le(g+\epsilon)n$ has probability
tending to one by Chebyshev's inequality. Each vector in the
event has probability
\[
          \mathcal Z_n^{-1}e^{-tK/Y}
              \le \mathcal Z_n^{-1}e^{-t(g-\epsilon)Z}.
\]
There must therefore be at least
$(1-o(1))\mathcal Z_n e^{t(g-\epsilon)Z}$ such vectors. This is at least
$\exp((c-\gamma)Z)$ for large $n$. Take
$\delta=1-g-\epsilon>0$.
\end{proof}

\begin{cor}\label{cor:primegroups}
If $S_{\mathrm{ab}}(n)$ denotes the number of distinct orders of
abelian subgroups of $S_n$, then
\[
       \log S_{\mathrm{ab}}(n)\sim\log S(n)\sim cZ .
\]
Also $\underline h(T)\ge c$.
\end{cor}
\begin{proof}
The direct product construction gives
$Q(n)\le S_{\mathrm{ab}}(n)\le S(n)$. Use
Propositions~\ref{prop:mixedlog} and \ref{prop:prime}.
For trees, replacing every $p$ in a prime partition by $p!$
preserves the budget and is injective by
Lemma~\ref{lem:triangular}. Thus $F(n)\ge Q(n)$ and
\eqref{treecomparison} applies.
\end{proof}

There is a direct proof of the equality
$S_{\mathrm{ab}}(n)=Q(n)$ at every degree. For a faithful
abelian group action take orbit representatives $x_i$.
The intersection of the stabilizers $G_{x_i}$ is trivial
because stabilizers are constant on orbits. Hence $G$
embeds in the product of the quotients $G/G_{x_i}$.
Their orders are the orbit sizes $u_i$. By divisibility
and Lemma~\ref{lem:sigma},
\[
         \sigma(|G|)\le\sum_i\sigma(u_i)\le \sum_i u_i=n.
\]
The reverse implication is the direct product construction.
This argument only needs the order, whereas the minimal
faithful permutation degree of an individual group has to
account for its internal structure.

\subsection{Solvable automorphisms in the plane}

The repeated cycles in the planar construction of
Section~\ref{sec:planar} may carry large symmetric groups. To
get the solvable assertion one must avoid this by making equal
cycles distinguishable at a small cost per cycle.

\begin{prop}\label{prop:solvplanar}
Let $S_{\rm pl}(n)$ count distinct orders of solvable full
automorphism groups of connected planar graphs on $n$ vertices.
Then $\log S_{\rm pl}(n)\sim cZ$.
\end{prop}
\begin{proof}
The upper bound follows from $S_{\rm pl}(n)\le S(n)$. For the
lower bound use the restricted family of
Proposition~\ref{prop:prime}. Assume $n$ sufficiently large that
$aY>5$. Given a vector in the family construct the following
graph with a chosen vertex $o$.

For every prime $p$ and $1\le j\le a_p$, take a cycle of length
$p$ with a new center adjacent to all its vertices. Join the
center to $o$ and attach a pendant path of length $j$ at that
center. Different wheels are otherwise disjoint. Add two more
vertices forming a triangle with $o$ and having no other incident
edges. These operations use
\[
       3+\sum_p p a_p + \sum_p\sum_{j=1}^{a_p}(1+j)
       \le 3+(1-\delta)n+(1+L)n/(aY)
\]
vertices. The upper bound is below $n-3$ for all sufficiently
large $n$. Make up the difference by a single path attached
at $o$. The graph is connected and planar. Each wheel can be
embedded with its center incident to the outer face by taking
a triangular face of the wheel as the outer one, then connected
to $o$ by the bridge. All paths can be drawn in the incident faces.

The vertex $o$ is intrinsically specified as the common neighbor
in a triangle of two adjacent vertices of degree two. The
wheel rims have degree three, the centers have larger degree,
and a pair of degree-two path vertices cannot occur on a triangle.
Thus $o$ is fixed. Its two triangle neighbors can be exchanged.
On deleting $o$, the extra path has at least three vertices.
It differs from the remaining two-vertex component of the
triangle and from every wheel with its pendant path. Its end
at $o$ is distinguished, so it contributes no symmetry.

Each wheel component is distinguished by the length of the
rim and the length of its path. Its center is fixed and its
only symmetries are the $2p$ choices of a dihedral symmetry
on the rim. All of these extend independently. The group is
a direct product of one group of order two and dihedral groups,
hence solvable, of order
\[
                         2\prod_p(2p)^{a_p}.
\]
The odd part recovers the vector. The number of possible
orders is at least $\exp((c-\gamma)Z)$ for every fixed
$\gamma>0$ and sufficiently large $n$ depending on $\gamma$.
\end{proof}

Notice that all wheel rim lengths tend to infinity in this
construction. It is the bounded multiplicity conclusion of
Proposition~\ref{prop:prime} that allows us to attach short
distinct paths at negligible total cost. The graph diameter
in Proposition~\ref{prop:solvplanar} is unrestricted, unlike
the graphs counted by $P(n)$.

\section{Changing the budget on products of factorials}\label{sec:JP}

We next compare $\log F(n)$ with $\log J(X_n)$. The relation
$X_n=Y^n$ is tuned to the scale of the active prime coordinates.
Directly bounding the largest possible product under the sum
constraint gives $n!$, whose logarithm is asymptotic to twice
$\log X_n$. The point is to count all values and to allow a
smaller order error in their logarithmic count.

Write $\mathcal J(x)$ for the set counted by $J(x)$. For a
nonnegative real $v$ we extend $F(v)$ by taking the integer
part of the argument. We will use the elementary consequence
of Theorem~\ref{thm:code}
\begin{equation}\label{smallfactorials}
        k=o(n)\quad\Longrightarrow\quad \log F(k)=o(Z).
\end{equation}
Indeed if $k\le\sqrt n$ then $\log F(k)=O(1+n^{1/4})$.
For $k>\sqrt n$ use $\log k\ge(\log n)/2$ in the estimate
for $A(k)$. Alternatively \eqref{smallfactorials} follows
directly from the factorial variation and the code in
Section~\ref{sec:code}, without any use of finite simple groups.

\subsection{Discarding a small excess}

\begin{lem}\label{lem:surplus}
If $k_n\ge0$ and $k_n=o(n)$, then
\[
                \log F(n+k_n)=\log F(n)+o(Z).
\]
More explicitly, one may reduce the sum of the arguments of
each input product to at most $n$, while the removed factors
have at most $(n+k_n+1)F(k_n)$ different products.
\end{lem}
\begin{proof}
For each integer being counted choose one representation of
cost at most $n+k_n$. If the sum exceeds $n$, discard factors
in any order until the remaining cost is at most $n$. The
sum discarded before the last deletion is strictly less than
the initial excess, so the product of all those factors belongs
to $\calF_{\lfloor k_n\rfloor}$. The last deletion contributes
a single factorial with argument at most $n+k_n$. A unit
contribution handles the case with no deletion. Multiplying
the remaining value by the removed product recovers the input.
Use \eqref{smallfactorials} and monotonicity of $F$.
\end{proof}

This proof is an example where the number of possible
\emph{products} discarded can be bounded even though the number
of possible discarded lists would give too large an error. A
last argument can be comparable to $n$, which explains why
it is handled separately.

\subsection{From total argument to value}

\begin{prop}\label{prop:fj}
For $X_n=Y^n$ we have
\[
                    \log F(n)\le\log J(X_n)+o(Z).
\]
\end{prop}
\begin{proof}
Choose a representation of each integer of $\calF_n$. First
record and drop every argument exceeding
$D=Y(\log n)^2$. Their number is at most
$n/D=Z/(\log n)^2$. Listing these arguments in binary and
recording the length costs $O(Z/\log n+\log n)=o(Z)$ bits.
Every remaining argument $d$ satisfies
\[
                   \log(d!)\le d\log D.
\]
Set $m=\lfloor n\log Y/\log D\rfloor$, so
$n-m=O(n\log\log n/\log n+1)=o(n)$. Trim the remaining
sum to $m$ by Lemma~\ref{lem:surplus}, with base degree $m$
and surplus $n-m$. The deleted contribution has logarithmic
count $o(Z)$ since $m\sim n$ and $Z_m\sim Z_n$. The retained
product has logarithm at most $m\log D\le n\log Y$, so it is
in $\mathcal J(X_n)$. Combining the three records proves the
bound.
\end{proof}

\subsection{Small primes for a value budget}

We isolate the only step where the sum of all factorial
arguments may be substantially larger than $n$. Fix a
representation
\[
                         m=\prod_j d_j!\le X_n,
             \qquad d_j\ge2.
\]
As $d!\ge2^{d-1}$, we have
$\sum_j d_j\le (2/\log 2)n\log Y$. In particular all
valuations are $O(n\log n)$, for instance by $\log_2 m$.
A sharper estimate is possible once the arguments exceed a
small fixed power of $n$.

\begin{lem}\label{lem:valuetail}
For a fixed absolute $C_6$ and $R\ge4$,
\[
 \limsup_{n\to\infty}\frac{\log|\rho_{W^c}(\mathcal J(X_n))|}{Z}
           \le C_6 \frac{1+\log R}{R}.
\]
\end{lem}
\begin{proof}
Record the valuations at all primes below $n^{1/4}$ individually.
Their total cost is $O(n^{1/4}\log n)=o(Z)$ bits.
Only arguments $d_j\ge n^{1/4}$ contribute to primes at least
$n^{1/4}$. By integration of $\log t$,
\[
              \log(d!)\ge d\log d-d+1.
\]
Thus the sum of the arguments in this range is at most
\[
             \frac{n\log Y}{(\log n)/4-1}\le 4n
\]
for all large $n$. Their product of factorials has variation
bounded by $4n/(y-1)$ on every interval starting at $y\ge2$.
Apply Lemma~\ref{lem:entropy} to the intervals below $Y/R$
and above $RY$ as in Corollary~\ref{cor:tail}, retaining
whole boundary intervals if necessary. There are only a
bounded number of additional intervals with $n<y\le 4n$,
each with bounded variation and logarithmic bit cost.
This proves the stated bound.
\end{proof}

\begin{prop}\label{prop:jf}
For $X_n=Y^n$,
\[
                    \log J(X_n)\le\log F(n)+o(Z).
\]
\end{prop}
\begin{proof}
On $W$, factorials of arguments below $Y/R$ contribute
nothing. For the other arguments the same integral lower
bound gives
\[
 \sum_{j:d_j\ge Y/R}d_j
     \le\frac{n\log Y}{\log Y-\log R-1}
     =n+O_R(n/\log n).
\]
For fixed $R$ the excess is $o(n)$. Lemma~\ref{lem:surplus}
therefore bounds the logarithmic count of the projection by
$\log F(n)+o_R(Z)$. Apply \eqref{splitcoords} and
Lemma~\ref{lem:valuetail} and let $R\to\infty$.
\end{proof}

Together Propositions~\ref{prop:fj} and \ref{prop:jf} prove
\eqref{Jformula} by \eqref{treecomparison}. This finishes
Theorem~\ref{thm:constants}.

\subsection{Transfer of limiting constants}

For $x>e$ put
\[
              J_0(x)=\frac{\log J(x)\log\log x}{\sqrt{\log x}}.
\]
At the sequence $X_n$ we have
\[
 \log X_n=n\log Y\sim \tfrac12 n\log n,\qquad
 \log\log X_n\sim\log n .
\]
It follows that
\begin{equation}\label{Jratio}
 J_0(X_n)=\sqrt 2\,\frac{\log F(n)}{Z_n}+o(1)
          =\sqrt 2\,\frac{\log T(n)}{Z_n}+o(1).
\end{equation}
We have used $\log F(n)=O(Z_n)$ to absorb the multiplicative
error from the slowly varying terms. The normalizing function
$\sqrt{\log x}/\log\log x$ varies by a factor $1+o(1)$
between $X_n$ and $X_{n+1}$ uniformly as $n\to\infty$.
This follows directly by bounding $\log x$ between
$\log X_n$ and $\log X_{n+1}$, whose ratio tends to one.
Monotonicity of $J$ now bounds the values of $J_0$ between
the endpoint values up to a factor $1+o(1)$ on either side.
Consequently
\begin{equation}\label{transferlimits}
 \liminf_{x\to\infty}J_0(x)=\sqrt2\,\underline h(T),
 \qquad
 \limsup_{x\to\infty}J_0(x)=\sqrt2\,\overline h(T).
\end{equation}

Sanna \cite[Theorem 1.1]{sanna} gives lower constant
$4\pi/\sqrt6$ and upper constant $7.788$ for $J_0$. Thus the
lower constant in tree normalization is $c$, which we also
obtained through prime partitions. The cited upper bound gives
\[
                    \overline h(T)\le 7.788/\sqrt 2.
\]
The comparison \eqref{transferlimits} shows that convergence of
$\log T(n)/Z_n$ is equivalent to convergence of $J_0(x)$. This
last convergence is posed as a question in \cite{sanna}. We
use the numerical bound only for the explicit upper estimate
below.

\begin{cor}\label{cor:upper}
One has
\[
 \overline h(A)\le\sqrt{c^2+\overline h(T)^2}
          \le \sqrt{4\pi^2/3+(7.788)^2/2}.
\]
\end{cor}
\begin{proof}
Splitting \eqref{mixed} according to the total prime cost gives
\[
                    M(n)\le\sum_{j=0}^n Q(j)F(n-j).
\]
The logarithm of the sum differs from the logarithm of its largest
term by at most $\log(n+1)$. Along a subsequence attaining the
limsup, choose maximizing $j$ and pass to a further subsequence
with $j/n\to\alpha\in[0,1]$. If $0<\alpha<1$ the quotient
$Z_j/Z_n$ tends to $\sqrt\alpha$ and
$Z_{n-j}/Z_n\to\sqrt{1-\alpha}$. If a cost is $o(n)$ its
logarithmic contribution is $o(Z)$ by \eqref{smallfactorials}
and $Q(k)\le F(k)$. Thus in all cases
\[
 \overline h(A)=\overline h(M)
          \le c\sqrt\alpha+\overline h(T)\sqrt{1-\alpha}.
\]
Apply Cauchy--Schwarz and the preceding upper bound.
\end{proof}

\section{A strict increase from adding cycles}\label{sec:strict}

An upper bound by counting both kinds of factors separately
does not show that mixing the two kinds produces more values.
In particular, an integer with a factorial representation can
also have a representation using individual primes at sufficiently
large degree. The argument here detects the extra choices in
the prime valuations of the product, without access to any
particular factorization.

\subsection{A family of readable changes}

For $m\in\calF_n$, order the primes in $[2Y,4Y]$ increasingly
and pair consecutive ones starting at the smallest. If the total
number is odd, omit the last unpaired prime. Use the same
pairing for all $m$. Call a pair $(p,q)$ with $p<q$ flat for
$m$ if $v_p(m)=v_q(m)$.

\begin{lem}\label{lem:flat}
For large $n$, every $m\in\calF_n$ has at least $\lfloor Z\rfloor$
flat pairs. If $\mathcal E$ is any subset of its flat pairs,
the map
\begin{equation}\label{lift}
               (m,\mathcal E)\longmapsto
               m\prod_{(p,q)\in\mathcal E}q
\end{equation}
is injective on all these choices together.
\end{lem}

\begin{proof}
By \eqref{pnt} the number of pairs is $(2+o(1))Z$.
The list of valuations of $m$ is nonincreasing by
\eqref{legendre}. Its initial term is at most
$n/(2Y-1)=(1/2+o(1))Z$. Each nonflat pair accounts for
at least one unit of decrease, and the pairs are disjoint.
Consequently at least $(3/2+o(1))Z$ pairs are flat, which
suffices.

In the output of \eqref{lift}, the valuation at $q$ exceeds
that at $p$ exactly for a selected pair. Every other pair
retains both its original entries. Thus the integer itself
determines $\mathcal E$, and division by the product of the
corresponding primes recovers $m$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.87cm,y=.56cm,font=\small]
\foreach \x in {1,3,5,7,9}{
 \fill[sea!6] ({\x-.34},.1) rectangle ({\x+1.34},5.8);
 \draw[gray!70] (\x,.3)--(\x,.1)--({\x+1},.1)--({\x+1},.3);
}
\draw[thick,sea] (1,5)--(2,5)--(3,4)--(4,3)--(5,3)--(6,3)--(7,2)--(8,2)--(9,2)--(10,1);
\foreach \x/\y in {1/5,2/5,3/4,4/3,5/3,6/3,7/2,8/2,9/2,10/1}{
 \fill[sea] (\x,\y) circle (2.2pt);
}
\foreach \x/\y in {6/3,8/2}{
 \draw[-{Stealth},thick,warm] (\x,{\y+.12})--(\x,{\y+.85});
 \fill[warm] (\x,{\y+1}) circle (2.4pt);
 \draw[warm,dashed,thick] ({\x-1},\y)--(\x,{\y+1});
}
\foreach \x/\y in {1.5/0,3.5/0,5.5/1,7.5/1,9.5/0}{
 \node[below] at (\x,0) {$\y$};
}
\end{tikzpicture}
\caption{A schematic monotone list with five pairs. A selected
pair is read from a strict rise within that pair. Comparisons
across the boundaries of pairs are ignored.}
\end{figure}

\begin{prop}\label{prop:extra}
For every fixed $0<\delta<1$, write $N=\lfloor(1+\delta)n\rfloor$.
Then
\begin{equation}\label{extra}
  \log M(N)\ge
    \log F(n)+\left(\frac{\delta}{4}\log\frac4\delta+o(1)\right)Z_n .
\end{equation}
\end{prop}
\begin{proof}
For each $m$ use the first $\lfloor Z\rfloor$ flat pairs and
select exactly $b=\lfloor\delta Z/4\rfloor$ of them. In
\eqref{lift} each extra prime costs at most $4Y$, so the
total extra cost is at most $\delta n$. The total cost is
integral and hence at most $N$. Apply Lemma~\ref{lem:flat}
and
\[
     \binom{\lfloor Z\rfloor}{b}
       =\prod_{j=0}^{b-1}\frac{\lfloor Z\rfloor-j}{b-j}
       \ \ge\ \left(\frac{\lfloor Z\rfloor}{b}\right)^b
\]
for $b\ge1$. Taking logarithms gives \eqref{extra}.
\end{proof}

\subsection{Passing to the lower and upper limits}

For the upper limit one may simply take a subsequence on which
$\log F(n)/Z_n$ tends to its upper limit. For the lower limit
we must cover every sufficiently large target degree. Given
an integer $N$, choose $n=\lfloor N/(1+\delta)\rfloor$. Then
$\lfloor(1+\delta)n\rfloor\le N$ and $M(N)$ is nondecreasing
in $N$ by the additive budget definition. In either argument
$Z_N/Z_n\to\sqrt{1+\delta}$. Thus for both choices of $h$,
\begin{equation}\label{ineqlimits}
      h(M)\ge
       \frac{h(F)+(\delta/4)\log(4/\delta)}
            {\sqrt{1+\delta}} .
\end{equation}
The monotonicity used here follows from the budget for $M$.
No monotonicity of a diameter-constrained graph count is required.

\begin{proof}[Proof of Theorem~\ref{thm:strict}]
All relevant upper limits are finite by Theorem~\ref{thm:code}.
Since $\sqrt{1+\delta}-1\le\delta/2$, choose $\delta>0$
so small that
\[
                  \frac14\log(4/\delta)>\frac12\overline h(F).
\]
Then \eqref{ineqlimits} gives $h(M)>h(F)$ for both choices
of limit. By Theorem~\ref{thm:comparison}, $h(M)=h(P)=h(B)=h(A)$
and $h(F)=h(T)=h(T_4)$. The left part of the chain follows
from Corollary~\ref{cor:primegroups}.
\end{proof}

As an explicit version one can use $\delta=e^{-12}$ in
\eqref{ineqlimits}, since $\overline h(F)\le7.788/\sqrt{2}$
by \eqref{transferlimits} and \cite{sanna}. Even without this
numerical estimate, using $h(F)\ge c$ directly in
\eqref{ineqlimits} gives
\[
 \underline h(A)\ \ge\
 \frac{c+(e^{-8}/4)(8+\log4)}{\sqrt{1+e^{-8}}}>c .
\]
For the last inequality it suffices that $(8+\log4)/4>c/2$,
which follows from $c<4$. The comparison with solvable groups
is therefore quantitative without using an upper constant
for Jordan--P\'olya numbers.

There is a useful distinction between the two conclusions.
Since $\log S(n)/Z_n$ converges, we have
$\log A(n)-\log S(n)\gg Z_n$ at every sufficiently large $n$.
For trees we have proved strict inequalities of corresponding
lower and upper limits. We have not proved the stronger pointwise
gap $\log A(n)-\log T(n)\gg Z_n$ without a convergence or
regularity assertion.

\section{Dependence on maximum degree}\label{sec:bounded}

The diameter-two lower bound for planar graphs uses a vertex
of degree $n-1$. For connected graphs of small maximum degree
one can refine the result by counting the available primes.
We include this refinement to describe how the full scale $Z$
is reached as the degree bound grows.

For $3\le D\le n-1$ let $B_D(n)$ count the distinct automorphism
orders of connected graphs on $n$ vertices with maximum degree
at most $D$. Let $T_D^{\rm deg}(n)$ be the corresponding tree
count. The superscript distinguishes this from the earlier
diameter-four restriction. Put
\[
                   t=\pi(D-1),\qquad
                   H(n,D)=t\log\left(1+\frac{n}{Dt}\right).
\]

\begin{theorem}\label{thm:deg}
Uniformly in $3\le D\le Y$ as $n\to\infty$,
\begin{align}
 \log T_D^{\rm deg}(n)&=H(n,D)+O(t),\label{degree1}\\
 \log B_D(n)&=H(n,D)+O(t+\log\tau(n)),\label{degree2}
\end{align}
where $\tau(n)$ is the number of positive divisors of $n$.
In the same range both logarithms are $\asymp H(n,D)$.
For $Y\le D\le n-1$ both are $\asymp Z$.

In particular if $3\le D=o(Y)$ both logarithms are
asymptotic to $H(n,D)$. For each fixed $D\ge3$,
\[
           T_D^{\rm deg}(n)\asymp_D n^{\pi(D-1)},\qquad
           B_D(n)=n^{\pi(D-1)+o(1)}.
\]
\end{theorem}

\subsection{The stabilizer at a vertex}

For a connected graph let $G$ be its automorphism group. At a
vertex $v$ let $G_i$ be the pointwise stabilizer of the ball
of radius $i$ about $v$. Thus $G_0=G_v$, and $G_i=1$ for
$i$ at least the diameter. This sequence is related to the use
of bounded branching in bounded-valence graph algorithms
\cite{luks}. Only the prime divisors of the successive indices
will be needed.

\begin{lem}\label{lem:local}
The order of $G_v$ is a product of powers of primes at most $D-1$ and
possibly one occurrence of $D$ if $D$ is prime. The part of
$|G|$ supported on primes above $D$ divides $n$. If $D$ is
prime then
\[
                          v_D(|G|)\le v_D(n)+1.
\]
\end{lem}
\begin{proof}
The image $G_0/G_1$ is a subgroup of the symmetric group on the
neighbors of $v$, of order dividing $D!$. For $i\ge1$, each
vertex $w$ at distance $i$ has at least one neighbor nearer
$v$. Its neighbors at distance $i+1$ form a set of size at most
$D-1$, preserved by $G_i$. The homomorphism from $G_i$ into
the product of symmetric groups on these sets has kernel
$G_{i+1}$ because every point at distance $i+1$ occurs in
at least one of the sets. Intersections of these sets do not
affect the kernel equality. This proves the claim about $G_v$.

For every orbit the orbit size is $|G|/|G_v|$ for a representative
$v$. Each orbit size is divisible by the full part of $|G|$
supported on primes above $D$. If $D$ is prime it is also
divisible by $D^{\max(0,v_D(|G|)-1)}$. Summing the orbit
sizes gives the assertions about $n$.
\end{proof}

Consequently the number of possible lists of valuations at
primes $\ge D$ is at most $2\tau(n)$. In fact the integer
specified by that list is a divisor of $n$ or $D$ times such
a divisor. For a tree there are at most two possibilities
in total. In the proof of Lemma~\ref{lem:treeweight}, at most
one root has $D$ children and every nonroot has at most $D-1$.
In the central-edge case both halves have at most $D-1$ children
at their roots, and the edge exchange costs only a factor of two.

\subsection{Counting the control at smaller primes}

Here we take care to retain the coefficient one multiplying
$t\log(1+n/(Dt))$. Using two independent entries for a signed
difference as in the binary code of Section~\ref{sec:code} would
lose that coefficient.

\begin{lem}\label{lem:truncated}
For $3\le D\le Y$ the logarithmic count of the lists
$\rho_{\{p<D\}}(m)$ with $m\in\A_n$ is at most
$H(n,D)+O(t)$ with an absolute constant.
\end{lem}
\begin{proof}
Partition the primes below $D$ into intervals
\[
     [D/2^{j+1},D/2^j),\qquad j=0,1,\ldots .
\]
For $r_j$ primes in an interval, record the absolute values
of the consecutive differences to zero and one sign bit per
difference. Theorem~\ref{thm:var}, with lower endpoint replaced
by $2$ if necessary, gives sum at most
$v_j=\lfloor 2^{j+1} C n/D\rfloor$. For $r_j>0$ the number of
choices is at most $2^{r_j}\binom{r_j+v_j}{r_j}$. Taking logs
gives at most
\[
       O(r_j)+r_j\log\left(1+\frac{2^{j+1} C n}{D r_j}\right).
\]
Increase $C$ to at least one. The logarithm in this expression
is at most
\[
  \log\left(1+\frac{n}{Dt}\right)
          +\log(2C)+j\log 2+\log(t/r_j)
\]
since $r_j\le t$. As $\sum_j r_j=t$, it remains to bound
$\sum j r_j$ and $\sum r_j\log(t/r_j)$ by $O(t)$.

For the first sum use
\[
       \sum_j j r_j\le
            \sum_{j\ge1}\pi(D/2^j)\ll D/\log(2D)\ll t .
\]
In the last estimate the indices with $D/2^j\ge\sqrt D$
give a geometric sum with denominator at least
$(\log D)/2$, and all remaining terms sum to $O(\sqrt D)$
even with $\pi(x)\le x$. The prime number theorem and finite
adjustment handle all $D\ge3$. For the second sum put
$w_j=r_j/t$ and $b_j=2^{-j-1}$. The inequality
$\log x\le x-1$ gives
\[
 \sum_{w_j>0}w_j\log(b_j/w_j)
          \le \sum_{w_j>0}(b_j-w_j)\le0.
\]
Hence $\sum_{w_j>0}w_j\log(1/w_j)\le\sum_j w_j(j+1)\log2$.
Multiplying by $t$ gives the assertion.
\end{proof}

\subsection{Encoding multiplicities on a path}

We construct a tree that records independent multiplicities
for primes up to $D-1$. The only significant cost of each
occurrence of a prime $p$ is the degree-$p$ branching at one
vertex. Taking slightly more space per occurrence lets us
avoid any permutation of equal branches.

\begin{lem}\label{lem:path}
Suppose $p_1,\ldots,p_k$ is a list of primes at most $D-1$
with
\[
                    10+\sum_{i=1}^k(p_i+2)\le n .
\]
There is a tree on $n$ vertices of maximum degree at most $D$
and automorphism order $\prod_i p_i!$ when $k\ge1$.
\end{lem}
\begin{proof}
Take a path with vertices numbered $0,1,\dots,m-1$, with
\[
                m=n-\sum_i(p_i+1)\ge k+10.
\]
At each position $i+2$ for $1\le i\le k$, attach a new vertex
with $p_i$ new leaf neighbors. Path vertices have degree at
most three, the new branching vertices have degree
$p_i+1\le D$, and the vertex count is $n$.

Delete simultaneously all leaves, and then repeat once. The
first deletion removes the two ends of the old path and all
the leaves attached through the new branching vertices. The
second removes the new ends and those branching vertices.
The remaining path from $2$ to $m-3$ is invariant under
automorphisms of the original tree. Its reversal is impossible
because position $3$ has degree three in the original tree and
its reflection $m-4$ has degree two. Thus every vertex of the
remaining path is fixed. The omitted ends extend uniquely and
the branching vertices are also fixed. Only their $p_i$ leaves
can be permuted, independently.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.79cm,y=.82cm]
\tikzset{v/.style={circle,inner sep=1.85pt,fill=ink}}
\draw[sea,line width=1.2pt] (2,0)--(10,0);
\draw (0,0)--(2,0) (10,0)--(12,0);
\foreach \x in {0,...,12}{
 \node[v] at (\x,0) {};
 \ifnum\x=4
   \node[above,font=\scriptsize] at (\x,.1) {\x};
 \else
   \node[below,font=\scriptsize] at (\x,-.1) {\x};
 \fi
}
\foreach \x/\d/\y in {3/2/1,4/3/-1,5/2/1}{
 \node[v,fill=warm] at (\x,{1.28*\y}) {};
 \draw (\x,0)--(\x,{1.28*\y});
 \foreach \j in {1,...,\d}{
  \node[v] (v\x-\j) at ({\x+.58*(\j-(\d+1)/2)},{2.25*\y}) {};
  \draw (\x,{1.28*\y})--(v\x-\j);
 }
}
\end{tikzpicture}
\caption{A path with three branching vertices added off the
path. After two rounds of removing leaves the indicated subpath
from 2 to 10 remains. Its original degrees distinguish the ends
by looking one step inward.}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:deg}]
For the upper estimates combine Lemmas~\ref{lem:local} and
\ref{lem:truncated} with the tree observation following
Lemma~\ref{lem:local}. For the lower estimate choose independently,
for each of the $t$ primes, a multiplicity in $[0,L]$ where
\[
       L=\left\lfloor\frac{n-10}{(D+1)t}\right\rfloor .
\]
For all nonzero choices Lemma~\ref{lem:path} applies. The
orders are pairwise distinct by Lemma~\ref{lem:triangular}.
If $L\ge1$, the number is at least $(1+L)^t-1$. Its logarithm
is at least $H(n,D)-O(t)$ since $1+L\gg 1+n/(Dt)$.
If $L=0$ we have $H(n,D)=O(t)$ and a path gives a nonempty
family. This proves \eqref{degree1} and \eqref{degree2}.

To see the uniform order of magnitude even when $n/(Dt)$ is
bounded, note first that for $D\le Y$ we have $Dt\ll n$ by
monotonicity and $Y\pi(Y)\sim 2n$. Therefore $H(n,D)\gg t$.
For large $D$ restrict the construction to the primes up to
$\lfloor D/10\rfloor$. Their number is at least a fixed
positive multiple of $t$ by the prime number theorem. The
cost of taking each once is at most
\[
     (Y/10+2)\pi(Y/10)\le n/2
\]
for large $n$. Arbitrary nonempty subsets already give
$\log T_D^{\rm deg}(n)\gg t$. For bounded $D$, the first
multiplicity construction applies with $L\to\infty$.
Combining these estimates with \eqref{degree1} proves
$\log T_D^{\rm deg}(n)\asymp H(n,D)$.

We have $H(n,D)\gg\log n$ for $D\le Y$. If $D\le n^{1/4}$
use $Dt\le D^2\le\sqrt n$, and otherwise use
$t\gg n^{1/4}/\log n$ and $H(n,D)\gg t$. The elementary bound
$\tau(n)=n^{o(1)}$ makes the divisor error negligible. Indeed,
for each $\epsilon>0$ one has $b+1\le 2^b\le p^{\epsilon b}$
for primes $p\ge2^{1/\epsilon}$ and integers $b\ge0$. For
the finitely many smaller primes one can use
$b+1\le C_{\epsilon,p}p^{\epsilon b}$ and multiply.
This proves the uniform order of magnitude for connected graphs.

If $D=o(Y)$ then $n/(Dt)\to\infty$. For $D\le n^{1/4}$
this was just checked. For larger $D$ use
$Dt\ll D^2/\log n=o(n)$. Hence $t=o(H(n,D))$ and the
relative errors vanish. At fixed $D$ the estimates specialize
to the last two assertions. Finally at $D=\lfloor Y\rfloor$,
$t\asymp Z$ and $H(n,D)\asymp Z$. The unrestricted upper
bound of Theorem~\ref{thm:code} and monotonicity in $D$ give
the conclusion for every larger degree bound.
\end{proof}

\section{Consequences for short descriptions}\label{sec:consequences}

\subsection{Degree-aware coding}

A count gives an immediate information bound for an encoder
that may use arbitrary computation. To make the leading
constant from Theorem~\ref{thm:deg} effective, it remains to
specify how the possible contributions from primes at least
$D$ are indexed. The action at an individual vertex gives the
needed common index set.

\begin{cor}\label{cor:degcode}
Suppose the sender has $n,D,m$ where $m$ is the automorphism
order of a connected graph on $n$ vertices of maximum degree
at most $D$. The receiver knows $n,D$. There is a deterministic
code with polynomial-time encoding and decoding, of length
\[
            \frac{H(n,D)}{\log 2}+O(t+\log\tau(n))
\]
for $3\le D\le Y$. For a tree the error can be taken to be
$O(t)$. In particular for $D=o(Y)$, $D\ge3$, the maximum
length is asymptotic to the information lower bound in each
class.
\end{cor}

\begin{proof}
For primes $p<D$ use the blocks of Lemma~\ref{lem:truncated}.
For each nonempty block use the binary index of the vector
of absolute differences with a slack entry, followed by the
fixed number $r_j$ of sign bits. Force the sign of zero to be
positive. The variation bound is computed using the endpoints
$D/2^{j+1}$ as in that lemma. All indices and block boundaries
can therefore be computed from the two size parameters. The
number of nonempty blocks is at most $t$, so the rounding
of the bit lengths costs at most $t$ further bits.

For the remaining primes list in increasing order all divisors
of $n$ and their products with $D$, using the union without
repetitions. This takes polynomial time in $n$ by trial
division. By Lemma~\ref{lem:local} the remaining integer is on
this list. Specify its index in $\lceil\log_2(2\tau(n))\rceil$
bits. For a tree use just one bit for the possible extra
factor $D$ when $D$ is prime. An invalid word may be mapped
to one. For $D=o(Y)$ both errors are $o(H(n,D))$ by
Theorem~\ref{thm:deg} and its proof. Distinct orders still
require different words, proving the last assertion.
\end{proof}

For example for fixed $D=3$ the only prime below $D$ is two.
The tree result says that $\log_2 n+O(1)$ bits suffice and
are necessary up to a bounded additive error. In the connected
case an order may also contain a prime much larger than three.
The example of the cycle on $p$ vertices, for an odd prime
$p>3$, has order $2p$. Its large prime part is a divisor of
$n=p$. The estimate through $\tau(n)$ uses that common
divisibility over all orbits.

As a growing-degree example, take $D=\lfloor n^\beta\rfloor$
with $0<\beta<1/2$ fixed. Then
\[
  t\sim\frac{n^\beta}{\beta\log n},\qquad
  \log\left(1+\frac{n}{Dt}\right)\sim(1-2\beta)\log n .
\]
The two classes thus have the same asymptotically optimal
bit length
\[
                \left(\frac{1-2\beta}{\beta\log 2}
                     +o(1)\right)n^\beta .
\]
At $D=\lfloor\sqrt n\rfloor$ the leading length becomes
\[
             \left(\frac{2}{\log 2}+o(1)\right)
                   \frac{\sqrt n\,\log\log n}{\log n}.
\]
This follows by retaining the $\log D$ in the denominator
of the prime count. At degrees of order $Y$ the error $O(t)$
in the logarithmic count may be as large as the main term.
The uniform $\asymp$ assertion in Theorem~\ref{thm:deg}
is the relevant one there.

\subsection{Lists conditioned on an auxiliary statistic}

Suppose there is a finite collection of graphs $\mathcal C_n$
on $n$ vertices with $U(n)$ distinct orders, and a statistic
$s_n$ computed on the graphs. An enumerator may know $n$
and the value of this statistic. We impose no limit on the
computational effort of the enumerator in the following lower
bound.

\begin{prop}\label{prop:statistic}
If the statistic has at most $K(n)$ possible values, a list
depending just on $n,s_n$ that always contains the true order
must have worst-case length at least $U(n)/K(n)$. For the
planar graphs counted by $P(n)$ and $\log K(n)=o(Z)$, this
requires worst-case logarithmic length at least
$\log A(n)-o(Z)$.
\end{prop}
\begin{proof}
Choose one graph for each of the $U(n)$ orders. At least
$U(n)/K(n)$ of the chosen graphs give the same statistic.
Their orders are distinct. For the last assertion use
\eqref{maincomparison}.
\end{proof}

For example, supplying the edge count, the maximum degree
and the number of vertices of any fixed finite list of
degrees leaves the leading logarithmic obstruction unchanged.
Even a growing list of $o(Z/\log n)$ integer statistics of
polynomial range has this property, provided the polynomial
bound is uniform. The result concerns the information actually
made available to the enumerator. A procedure with the entire
graph in hand has access to many more possible inputs.

\subsection{Reading a short order by parallel questions}

The deterministic code also has a direct bounded-query
consequence. We state it to clarify the role of the encoder
in a complexity setting. A decision predicate on the codes
can inspect the whole order, so a bit of the code is generally
a different predicate from a bit in the usual binary notation.

\begin{prop}\label{prop:parallel}
There is a fixed decision language $L$ such that the full
automorphism order of an $n$-vertex graph can be recovered in
polynomial time with $O(Z)$ nonadaptive queries to $L$.
Every query is of the form $(X,j)$ where $X$ is the original
graph and $j$ a code position. Moreover $L$ is decidable
in polynomial time with an oracle for graph isomorphism.
\end{prop}

\begin{proof}
Let $L$ ask whether position $j$ in the fixed-length code
of $|\Aut(X)|$ contains one, rejecting out-of-range positions.
The length depends only on $n$, so the questions can be
prepared simultaneously. Run the decoder on the vector of
answers. To decide $L$ with a graph isomorphism oracle, fix
the vertices of $X$ in their input order and compute at each
step the orbit size of the next vertex under the pointwise
stabilizer of the preceding ones. Membership in that orbit
is a colored isomorphism test, using distinct colors for the
already fixed vertices and one additional color to compare
the next vertex with its proposed image. The already fixed
vertices are excluded from the possible images.

For clarity these colored tests can use ordinary graph
isomorphism. Number the colors from one through the number of
colors present and attach $n+i$ leaves at each old vertex of
color $i$. All old vertices now have degree greater than one.
The number of degree-one neighbors specifies the color, and
each colored isomorphism extends by matching leaves. The size
is polynomial in $n$. The product of the orbit sizes is the
order by the stabilizer chain, so the encoder and bit test
complete the decision.
\end{proof}

In Proposition~\ref{prop:parallel} the $O(Z)$ bound applies
to the designated language $L$. Evaluating a query by the
last part of the proof can require many graph isomorphism tests.
The construction makes no assertion of $O(Z)$ queries directly
to graph isomorphism. The lower bound of
Theorem~\ref{thm:code} applies when the decoder receives only
the degree and the message. A query algorithm permitted to use
the original input in decoding is outside that lower bound.

\section{Questions left by the comparisons}

The exact leading constant for $\log A(n)$ remains undetermined.
The comparison \eqref{floorest} replaces the problem, to
arbitrarily small error at scale $Z$, by counting distinct
vectors of the form \eqref{floor}. For fixed $R$ the number
of coordinates there is asymptotic to $2(R-1/R)Z$, yet
large arguments can affect several coordinates together.
A limit for $Z^{-1}\log H_R(n)$ for every sufficiently large
fixed $R$ would imply convergence for the original problem.
Indeed the difference of the upper and lower limits for
$\log A(n)/Z$ would be at most $\eta(R)$, which tends to zero.

The factorial-only question is linked by \eqref{transferlimits}
to the asymptotic constant for Jordan--P\'olya numbers. It
would be interesting to determine whether the contribution of
general factorial products to the leading constant exceeds
that from prime factorials. The strict gap in
Theorem~\ref{thm:strict} uses primes as separate multipliers.
A product consisting only of factorials preserves monotonicity
of the entire valuation list, so the strict-rise construction
does not answer the factorial-only question.

A further question concerns the gap between a computable code
of optimal order of magnitude and a computable code of optimal
leading length. For small degree bounds Corollary~\ref{cor:degcode}
attains the latter. For all permutation groups our effective
code retains a constant from a structural inequality. The
comparison to \eqref{floor} is a counting statement. Turning it
into a leading-length efficient encoding would require a way
to index the resulting set of distinct vectors.

\section*{Acknowledgment and provenance}
David Ganz directed the project and selected the research
questions. The arguments and manuscript were developed with
OpenAI Codex from earlier research material. The mathematical
checks were informal. No independent human verification or
formal verification is claimed.


\begin{thebibliography}{99}
\addcontentsline{toc}{section}{References}

\bibitem{bcgt}
R. Beals, R. Chang, W. Gasarch and J. Tor\'an,
\href{https://doi.org/10.4086/cjtcs.1999.001}{On finding the
number of graph automorphisms},
\emph{Chicago Journal of Theoretical Computer Science}
\textbf{1999} (1999), Article 1.
\href{https://www.cs.umd.edu/~gasarch/papers/numauto.pdf}{Author
version}, Theorem 6.3 and Section 7.

\bibitem{atlas}
J. H. Conway, R. T. Curtis, S. P. Norton, R. A. Parker and
R. A. Wilson,
\emph{Atlas of Finite Groups}, Clarendon Press, Oxford, 1985.

\bibitem{cover}
T. M. Cover,
\href{https://doi.org/10.1109/TIT.1973.1054929}{Enumerative source
encoding}, \emph{IEEE Transactions on Information Theory}
\textbf{19} (1973), 73--77.

\bibitem{dav}
H. Davenport, \emph{Multiplicative Number Theory},
third edition, revised by H. L. Montgomery, Graduate Texts in
Mathematics 74, Springer, 2000.

\bibitem{ddrv}
J.-M. De Koninck, N. Doyon, A. A. B. Razafindrasoanaivolala
and W. Verreault, Bounds for the counting function of the
Jordan--P\'olya numbers,
\emph{Archivum Mathematicum (Brno)} \textbf{56} (2020),
141--152. \ax{2107.09114}.

\bibitem{dm}
J. D. Dixon and B. Mortimer,
\emph{Permutation Groups}, Graduate Texts in Mathematics 163,
Springer, 1996.

\bibitem{fhl}
M. Furst, J. Hopcroft and E. Luks,
\href{https://hdl.handle.net/1813/6282}{Polynomial-time algorithms
for permutation groups}, Cornell University Technical Report
TR 80-442, 1980.

\bibitem{ganz}
\href{https://hexagonmath.org/abs/2612.12042v1}{The complexity
of a single bit of the graph automorphism order},
Hexagon 2612.12042v1, 2026. Sponsored by David Ganz.

\bibitem{gprv}
S. P. Glasby, C. E. Praeger, K. Rosa and G. Verret,
Bounding the composition length of primitive permutation groups
and completely reducible linear groups, \ax{1712.05520}.

\bibitem{gls}
D. Gorenstein, R. Lyons and R. Solomon,
\emph{The Classification of the Finite Simple Groups, Number 3},
Mathematical Surveys and Monographs 40.3,
American Mathematical Society, 1998.

\bibitem{gmps}
S. Guest, J. Morris, C. E. Praeger and P. Spiga,
On the maximum orders of elements of finite almost simple groups
and primitive permutation groups, \ax{1301.5166}.
See especially \href{https://arxiv.org/pdf/1301.5166v1\#page=16}
{Table 4 of the first version}.

\bibitem{hr}
G. H. Hardy and S. Ramanujan,
\href{https://doi.org/10.1112/plms/s2-17.1.75}{Asymptotic
formulae in combinatory analysis},
\emph{Proceedings of the London Mathematical Society}
(2) \textbf{17} (1918), 75--115.

\bibitem{jordan}
C. Jordan, \href{https://doi.org/10.1515/9783112389409-014}{Sur les assemblages de lignes},
\emph{Journal f\"ur die reine und angewandte Mathematik}
\textbf{70} (1869), 185--190.

\bibitem{knz}
P. Klav\'ik, R. Nedela and P. Zeman,
Jordan-like characterization of automorphism groups of planar
graphs, \ax{1506.06488}.

\bibitem{kl}
P. Kleidman and M. Liebeck,
\emph{The Subgroup Structure of the Finite Classical Groups},
London Mathematical Society Lecture Note Series 129,
Cambridge University Press, 1990.

\bibitem{landau}
E. Landau, \"Uber die Maximalordnung der Permutationen
gegebenen Grades, \emph{Archiv der Mathematik und Physik}
(3) \textbf{5} (1903), 92--103.

\bibitem{lps}
M. W. Liebeck, C. E. Praeger and J. Saxl,
\href{https://doi.org/10.1017/S144678870003216X}{On the
O'Nan--Scott theorem for finite primitive permutation groups},
\emph{Journal of the Australian Mathematical Society}
(Series A) \textbf{44} (1988), 389--396.

\bibitem{luks}
E. M. Luks,
\href{https://doi.org/10.1016/0022-0000(82)90009-5}{Isomorphism of
graphs of bounded valence can be tested in polynomial time},
\emph{Journal of Computer and System Sciences} \textbf{25}
(1982), 42--65.

\bibitem{mv}
H. L. Montgomery and R. C. Vaughan,
\emph{Multiplicative Number Theory I. Classical Theory},
Cambridge Studies in Advanced Mathematics 97,
Cambridge University Press, 2007.

\bibitem{np}
L. Naughton and G. Pfeiffer, Integer sequences realized by the
subgroup pattern of the symmetric group,
\emph{Journal of Integer Sequences} \textbf{16} (2013),
Article 13.5.8. \ax{1211.1911}.

\bibitem{oeis}
OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer
Sequences}, entries \seqid{A218913}, \seqid{A218914},
\seqid{A095348} and \seqid{A391694}.

\bibitem{rt}
C. M. Roney-Dougal and G. Tracey, Subgroups of symmetric
groups: enumeration and asymptotic properties, \ax{2503.05416}.

\bibitem{rs}
K. F. Roth and G. Szekeres,
\href{https://doi.org/10.1093/qmath/5.1.241}{Some asymptotic
formulae in the theory of partitions},
\emph{Quarterly Journal of Mathematics} \textbf{5} (1954),
241--259.

\bibitem{sanna}
C. Sanna, Counting Jordan--P\'olya numbers,
\ax{2612.24701v1}, 2026.

\bibitem{scott}
L. L. Scott,
\href{https://doi.org/10.1090/pspum/037/604599}{Representations
in characteristic $p$}, in \emph{The Santa Cruz Conference on
Finite Groups}, Proceedings of Symposia in Pure Mathematics 37,
American Mathematical Society, 1980.

\bibitem{seress}
\'A. Seress,
\href{https://www.cambridge.org/core/books/permutation-group-algorithms/199629665EC545A10BCB99FFE6AAFD25}
{\emph{Permutation Group Algorithms}},
Cambridge Tracts in Mathematics 152,
Cambridge University Press, 2003.

\bibitem{vaughan}
R. C. Vaughan,
\href{https://doi.org/10.1007/s11139-007-9037-5}
{On the number of partitions into primes},
\emph{The Ramanujan Journal} \textbf{15} (2008), 109--121.

\bibitem{wilson}
R. A. Wilson, \emph{The Finite Simple Groups}, Graduate Texts
in Mathematics 251, Springer, 2009.

\end{thebibliography}
\end{document}